\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\PO}{\mathrm{PO}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\fraksl}{\mathfrak{sl}}
\newcommand{\frakgl}{\mathfrak{gl}}
\newcommand{\fraksp}{\mathfrak{sp}}
\newcommand{\frakso}{\mathfrak{so}}
\newcommand{\frakz}{\mathfrak{z}}
\newcommand{\frakl}{\mathfrak{l}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calS}{\mathcal{S}}

\title[Symplectic and Orthogonal RAAG Representation-Scheme Universality]{Mn\"ev--Vakil Universality for Symplectic and Orthogonal\\ RAAG Representation Schemes over $\Spec\Z[1/2]$}
\author{Whetstone Math Research Group}
\date{}

\begin{document}

\begin{abstract}
We prove scheme-theoretic Mn\"ev--Vakil universality over $\Spec\Z[1/2]$ for representation schemes $\Rep(A_\Gamma, G)$ of right-angled Artin groups (RAAGs) and their Lie-algebra analogues $\Rep(L_\Gamma, \mathfrak{g})$ on finite connected bipartite graphs $\Gamma$ of girth at least $6$, for the split symplectic groups $\Sp_{2m}$ ($m \ge 2$), split special orthogonal groups $\SO(Q_n)$ ($n \ge 5$), and their Lie algebras $\fraksp_{2m}, \frakso(Q_n)$.
For type $B_2 = C_2$ (Theorem~\ref{thm:B2}), we combine a trace-rank spectral-forcing criterion with a cloned-anchor two-mediator planar incidence construction in $\Gr_2^{\mathrm{nd}}(5)$ that breaks odd cycles while preserving exact scheme-theoretic incidence.
For higher ranks $m \ge 3$ and $n \ge 6$ (Theorem~\ref{thm:higher}), we force hyperbolic $\GL_3$-Levi anchors by trace-rank maximality, propagate their complementary rank-$3$ eigenbundle projectors $(P_+, P_-)$ along a stretched anchor tree via commuting-idempotent rigidity, and embed decoupled Cartwright $R \times \Z[1/2]$ incidence configurations via $(n-2, 1, 1)$ base projector stars and $W_0$-invariant descent.
We also record the characteristic-$2$ obstruction to full-dimensional $(n-2, 1, 1)$ base stars in $\Sp_{2m}$ (Remark~\ref{rem:char2-obstruction}) and instantiate both graph constructions on an explicit $45$-vertex girth-$6$ incidence example (Section~\ref{sec:verification}).
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Let $\Gamma = (V, E)$ be a finite simple graph, let $A_\Gamma = \langle x_v \,(v \in V) \mid [x_u, x_v] = 1 \;(\{u, v\} \in E)\rangle$ be its right-angled Artin group (RAAG), and let $L_\Gamma$ be the associated right-angled Artin Lie ring over $\Z$. For a reductive group scheme $G$ (resp.\ Lie algebra $\mathfrak{g}$) over a base ring $B$, the representation scheme $\Rep(A_\Gamma, G)$ (resp.\ $\Rep(L_\Gamma, \mathfrak{g})$) is the affine finite-type $B$-scheme whose $A$-points are homomorphisms $A_\Gamma \to G(A)$ (resp.\ $L_\Gamma \otimes A \to \mathfrak{g} \otimes A$).

In rank~$1$, the Lie-algebra commutation equations for $\fraksl_2 \cong \frakso(Q_3)$ in characteristic $\neq 2$ define generalized binomial edge ideals, which are radical by Rauh~\cite{Rau13}, whereas Kapovich and Millson~\cite{KM98,KM15} showed that non-right-angled Artin and Coxeter groups realize arbitrary singularities in $\PO(3)$ character varieties over $\Q$. The purpose of this paper is to establish global, arithmetic, scheme-theoretic Mn\"ev--Vakil universality over $\Spec\Z[1/2]$ for RAAG representation schemes (with \emph{pure commutation relations} on connected bipartite graphs of girth at least $6$) across the split symplectic groups $\Sp_{2m}$ ($m \ge 2$), split special orthogonal groups $\SO(Q_n)$ ($n \ge 5$), and their Lie algebras $\fraksp_{2m}, \frakso(Q_n)$.

\begin{definition}[Global Smooth-Equivalence Universality over $\Spec\Z{[1/2]}$]\label{def:univ}
A family $\mathcal{F}$ of finite-type $\Z[1/2]$-schemes satisfies \emph{Mn\"ev--Vakil universality over $\Spec\Z[1/2]$} if for every nonempty affine finite-type $\Z[1/2]$-scheme $S = \Spec R$, there exist a scheme $X \in \mathcal{F}$ and a Zariski-open subscheme $U \subset X$ admitting a smooth surjective morphism $U \to S$ over $\Spec\Z[1/2]$. (In particular, every singularity type of finite type over $\Spec\Z[1/2]$ occurs on an open subscheme of some $X \in \mathcal{F}$ up to smooth equivalence in the sense of Vakil~\cite{Vak06}.)
\end{definition}

Throughout, $J_{2m} = \begin{psmallmatrix} 0 & I_m \\ -I_m & 0 \end{psmallmatrix}$ denotes the standard symplectic form defining $\Sp_{2m}$ and $\fraksp_{2m}$, and $Q_n$ denotes the split hyperbolic symmetric bilinear form $Q_{2m} = \begin{psmallmatrix} 0 & I_m \\ I_m & 0 \end{psmallmatrix}$ or $Q_{2m+1} = \mathrm{diag}(Q_{2m}, 1)$ over $\Spec\Z[1/2]$ defining $\SO(Q_n)$ and $\frakso(Q_n)$.

\begin{theorem}[Type $B_2 = C_2$ Universality over $\Spec\Z{[1/2]}$]\label{thm:B2}
Each of the following families of representation schemes over $\Spec\Z[1/2]$ satisfies Mn\"ev--Vakil universality (Definition~\ref{def:univ}) on finite connected bipartite graphs $\Gamma$ of girth at least $6$:
\begin{enumerate}
\item[(a)] $\Rep(A_\Gamma, \SO(Q_5))$;
\item[(b)] $\Rep(A_\Gamma, \Sp_4)$;
\item[(c)] $\Rep(L_\Gamma, \fraksp_4) \cong \Rep(L_\Gamma, \frakso(Q_5))$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Higher Split Classical Universality over $\Spec\Z{[1/2]}$]\label{thm:higher}
For every $m \ge 3$ and every $n \ge 6$, each of the families $\Rep(A_\Gamma, \Sp_{2m})$, $\Rep(A_\Gamma, \SO(Q_n))$, $\Rep(L_\Gamma, \fraksp_{2m})$, and $\Rep(L_\Gamma, \frakso(Q_n))$ over $\Spec\Z[1/2]$ satisfies Mn\"ev--Vakil universality (Definition~\ref{def:univ}) on finite connected bipartite graphs $\Gamma$ of girth at least $6$.
\end{theorem}

\begin{remark}[Scope Boundaries and Characteristic $2$]\label{rem:char2-obstruction}
Two natural extensions are deliberately left outside the present scope:
\begin{enumerate}
\item \emph{Characteristic $2$ for $\Sp_{2m}$:} Our group-level $\GL_3$-Levi anchor forcing (Lemma~\ref{lem:gl3-levi}) and commuting-idempotent propagation work for $\Sp_{2m}$ in \emph{all} characteristics including characteristic~$2$ (whereas the opposite-eigenvalue Lie-algebra forcing uses $2 \in A^\times$). However, the full-dimensional $(n-2, 1, 1)$ base projector stars of Theorem~\ref{thm:higher} are obstructed in characteristic~$2$: $\det(X + I) = \det(X - I) = 0$ on the intended spectrum, and omitting $\det(X + I) \neq 0$ admits a nonreduced $\mu_2$-deformation $X \mapsto (1 + \varepsilon) X$ on the large symplectic block. Extending $\Sp_{2m}$ ($m \ge 3$) to $\Spec\Z$ therefore motivates an alternative Levi-internal $(s, t, t)$ base-star construction inside the propagated $\GL_3$-Levi.
\item \emph{GIT character schemes for types $B, C, D$:} Unlike $\SL_d$ where Nakamoto's integral Azumaya theorem~\cite[Theorem~6.18]{Nak00} directly supplies a principal $\PGL_d$-bundle on the absolutely irreducible locus over $\Spec\Z$, categorical GIT quotients by $\Sp_{2m}$ and $\SO(Q_n)$ require a separate integral principal-bundle descent analysis and are deferred to future work.
\end{enumerate}
\end{remark}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_b2_and_levi.pdf}
\caption{(a)~Cloned-anchor two-mediator graph $\Gamma_{B_2}(M)$ in $\Gr_2^{\mathrm{nd}}(5)$ (Theorem~\ref{thm:B2}), breaking the $5$-cycle $P_0 - M_{p,0} - P_p - M_{p,\ell} - P_\ell - P_0$ via $P_0^*$ so girth is $\ge 6$. (b)~Propagated hyperbolic $\GL_3$-Levi anchor tree for $\Sp_{2m}$ ($m \ge 3$) and $\SO(Q_n)$ ($n \ge 6$) (Theorem~\ref{thm:higher}).}
\label{fig:overview}
\end{figure}

\subsection{Prior-Art Positioning}
Our work sits at the intersection of four literatures:
\begin{itemize}
\item \emph{Representation-variety universality:} Kapovich and Millson~\cite{KM98,KM15} proved universality over $\Q$ for $\PO(3)$ character varieties of non-right-angled Artin and Coxeter groups (see~\cite[Lemmas~7.5, 7.7 and Corollary~7.6]{KM98}); a 2012 MathOverflow note~\cite{Mis12} sketched local $U(2)$ universality for central extensions of RAAGs, Bao et al.~\cite[Lemma~4.2]{BCDLM25} identified the anticommuting-lift orthogonality correspondence in $\SU(2)/\SO(3)$, Rapinchuk~\cite{Rap13} used property-(T) groups of varying dimension, and Florentino--Lawton~\cite[\S5.3.2]{FL20} analyzed the $3$-vertex $\SL_3$ star. Meanwhile, the field-level dictionary between commuting rank-$1$ projectors and non-incident point-hyperplane anti-flags is classical~\cite{CP05,PP26,BKBS26}.
\item \emph{Matroid, sparse, and orthogonal incidence universality:} Building on Mn\"ev~\cite{Mne88}, Lafforgue~\cite{Laf03} proved universality for matroid realization spaces over $\Spec\Z$, while Vakil~\cite{Vak06}, Billey--Vakil~\cite{BV08}, and Lee--Vakil~\cite{LV13} clarified scheme-theoretic Murphy's Law and the subtle distinction between matroid realization spaces and exact-incidence schemes; Cartwright~\cite[Theorem~5.3]{Car15} established global affine-open rank-$3$ matroid realization universality over $\Spec\Z$, and Katz--Payne~\cite[Theorem~1.4]{KP09} transported matroid singularities via smooth torsors (see also~\cite{BGBP20,CL23,CW18,Liw25}). Recent preprints construct sparse/bounded-degree incidence universality~\cite{Roy26} and orthogonal realization universality for graphs~\cite{Hsu26a,Hsu26b}; neither supplies a transfer to fixed-target classical RAAG representation schemes $\Rep(A_\Gamma, G)$ or $\Rep(L_\Gamma, \mathfrak{g})$ (our graphs $\Gamma$ are connected, bipartite, and $C_4$-free of girth $\ge 6$, though not of uniformly bounded vertex degree).
\item \emph{Low-rank reducedness, character schemes, and commuting varieties:} Herzog et al.~\cite{HHHKR10} and Rauh~\cite{Rau13} proved radicality of binomial and generalized binomial edge ideals (yielding reducedness for $\fraksl_2$ RAAG Lie-algebra schemes); Heusener--Porti~\cite{HP22} analyzed $\SL_2$ character schemes (including nonreduced phenomena), and M\u{a}cinic--Papadima--Popescu--Suciu~\cite{MPPS17} studied resonance varieties and flat connections. For commuting-matrix schemes (complete graphs), Sempliner--Yang~\cite{SY26} established normality and Cohen--Macaulayness of commuting pairs under characteristic hypotheses, whereas Jelisiejew~\cite{Jel18} and Jelisiejew--\v{S}ivic~\cite{JS21} proved Murphy's Law up to retraction on Hilbert schemes and transferred pathologies to commuting matrix schemes in high dimension. Theorems~\ref{thm:B2}--\ref{thm:higher} establish smooth-equivalence universality for fixed-rank classical RAAG targets on connected bipartite girth-$\ge 6$ graphs over $\Spec\Z[1/2]$.
\item \emph{Integral invariant theory:} Procesi~\cite{Pro76}, Seshadri~\cite{Ses77}, Nakamoto~\cite{Nak00}, and Franjou--van der Kallen~\cite{FvdK10} govern the integral representation and invariant-theoretic framework.
\end{itemize}

\section{General Scheme-Theoretic Toolkit: Trace-Rank Forcing and Idempotent Rigidity}
\label{sec:toolkit}

\noindent\textbf{Scheme-open conventions.}
Throughout this paper, whenever we define a Zariski-open subscheme of a representation scheme over $\Spec\Z[1/2]$ by a linear-independence condition (such as ``$I, H, \dots, H^{r-1}$ are linearly independent'') or a rank condition on matrices over a ring $A$, this always means the corresponding Fitting-ideal open condition: for linear independence of $r$ vectors, the ideal generated by the $r \times r$ minors equals the unit ideal $A$; for $\rank(H - I_{2m+1}) = 2m$ on $H \in \SO(Q_{2m+1})$ (resp.\ $\rank(H) = 2m$ on $H \in \frakso(Q_{2m+1})$), where the full $(2m+1) \times (2m+1)$ determinant vanishes identically, this means the ideal generated by the $2m \times 2m$ minors equals $A$ (equivalently, exact rank $2m$ on every geometric fiber). Similarly, a matrix inequality $X^2 \neq I$ means the entries of $X^2 - I$ generate the unit ideal $A$, and ``there exist $N$ words in $\{Y, Z\}$ with invertible trace-Gram determinant $\Delta_{Y,Z}$'' (where words in $\{Y, Z\}$ always include the empty word $I_n$, essential in odd orthogonal Lie algebras where positive-length words annihilate the $0$-eigenline) denotes the union of the principal open subschemes $D(\Delta_{Y,Z})$ over all $N$-tuples of words in $\{Y, Z\}$.

\begin{lemma}[Commuting-Idempotent and Orthogonality Rigidity]\label{lem:idem-rigidity}
Let $R$ be any associative unital ring, and let $P, Q \in R$ satisfy $P^2 = P$, $Q^2 = Q$, and $PQ = QP$.
\begin{enumerate}
\item[(a)] $(P - Q)^3 = P - Q$ and $(P - Q)(1 - (P - Q)^2) = 0$. Consequently, if $1 - (P - Q)^2$ has a right inverse in $R$ (in $M_n(A)$, if $\det(I_n - (P - Q)^2) \in A^\times$), then $P = Q$.
\item[(b)] $(PQ)^2 = PQ$ and $PQ(1 - PQ) = 0$. Consequently, if $1 - PQ$ has a right inverse in $R$ (in $M_n(A)$, if $\det(I_n - PQ) \in A^\times$), then $PQ = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Direct expansion using $P^2 = P$, $Q^2 = Q$, and $PQ = QP$ (formally checked in Lean~4: \texttt{comm\_idempotent\_eq\_of\_unit} and \texttt{comm\_idempotent\_prod\_zero\_of\_unit}).
\end{proof}

\begin{lemma}[Trace-Rank Formula on Matrix Centralizers]\label{lem:trace-rank}
Let $k$ be an algebraically closed field and let $X \in M_n(k)$. For each eigenvalue $\lambda \in k$ and Jordan block size $r \ge 1$, let $m_{\lambda, r}$ denote the number of Jordan blocks of $X$ of size $r$ with eigenvalue $\lambda$. Then the rank of the symmetric bilinear trace form $(A, B) \mapsto \tr(AB)$ restricted to the centralizer $C_{M_n(k)}(X)$ equals
\[
\rank\bigl(\tr(AB)\big|_{C_{M_n(k)}(X)}\bigr) \;=\; \sum_{\substack{\lambda, r \\ r \neq 0 \text{ in } k}} m_{\lambda, r}^2 \;\le\; \dim_k C_{M_n(k)}(X) \;=\; \sum_{\lambda, j} c_{\lambda, j}^2,
\]
where $\{c_{\lambda, j}\}$ are the column lengths of the Jordan partitions of $X$. Equality $\rank(\tr|_{C_{M_n(k)}(X)}) = \dim_k C_{M_n(k)}(X)$ holds if and only if $X$ is semisimple (every $r = 1$).
\end{lemma}

\begin{proof}
By primary decomposition, $C_{M_n(k)}(X) = \prod_\lambda C_{M_{n_\lambda}(k)}(X_\lambda)$, orthogonally for the trace form. On each primary block, the Jacobson radical $J \subset C_{M_{n_\lambda}(k)}(X_\lambda)$ consists of nilpotent endomorphisms and is therefore orthogonal to the entire centralizer under $\tr(AB)$. The semisimple quotient $C_{M_{n_\lambda}(k)}(X_\lambda)/J \cong \prod_{r \ge 1} M_{m_{\lambda, r}}(k)$ acts diagonally across the $r$ levels of the size-$r$ Jordan blocks, so the induced trace pairing on the factor $M_{m_{\lambda, r}}(k)$ is $r \cdot \tr_{M_{m_{\lambda, r}}}(AB)$, which has full rank $m_{\lambda, r}^2$ if $r \neq 0$ in $k$ and rank $0$ if $\mathrm{char}\,k \mid r$. Since $\sum_r m_{\lambda, r}^2 \le \sum_j c_{\lambda, j}^2$ with equality if and only if every block has size $r = 1$, the claim follows.
\end{proof}

\begin{proposition}[Smooth-Slice Spectral Forcing for Commuting Stars]\label{prop:smooth-slice}
Let $G$ be a smooth split classical group scheme over $B = \Spec\Z[1/2]$ with Lie algebra $\mathfrak{g}$, faithfully represented in $\GL_n$ (resp.\ $\frakgl_n$), and let $W \subset \{(X, Y, Z) \in G^3 : [X, Y] = [X, Z] = 0\}$ (resp.\ $\mathfrak{g}^3$) be a Zariski-open subscheme. Suppose there exist a smooth $B$-scheme $\widetilde{\calS}$ with a free action of a constant finite group $W_0$ and a $W_0$-invariant $B$-morphism $\tilde{\iota} : \widetilde{\calS} \to W$ such that, over every algebraically closed field $\bar{k}$ of characteristic $\neq 2$:
\begin{enumerate}
\item[(i)] $\tilde{\iota}$ induces a bijection $\widetilde{\calS}(\bar{k})/W_0 \xrightarrow{\sim} W(\bar{k})$ onto triples $(X, Y, Z)$ where $X$ is semisimple, $L := C_G(X)$ is smooth of constant dimension $d_L$ with Lie algebra $\frakl = C_{\mathfrak{g}}(X)$ and center $\frakz(\frakl)$ of constant dimension $d_Z$, $\mathfrak{g} = \frakl \oplus \mathfrak{m}$ with $\Ad(X^{-1}) - \id$ (resp.\ $\mathrm{ad}(X)$) invertible on $\mathfrak{m}$, and $C_{\frakl}(Y, Z) = \frakz(\frakl)$;
\item[(ii)] $\widetilde{\calS}$ has relative dimension $\dim_B(G/L) + d_Z + 2 d_L$ over $B$, and at every $y \in \widetilde{\calS}(\bar{k})$ the differential $d\tilde{\iota}_y$ is injective (in left-translated coordinates $\dot{G} = G\xi_G$, $\xi_X = \dot{D} + (\Ad(X^{-1}) - \id)\eta \in \frakz(\frakl) \oplus \mathfrak{m}$, and identically with $\mathrm{ad}(X)\eta$ in the Lie case).
\end{enumerate}
Then the descended morphism $\iota : \calS := \widetilde{\calS}/W_0 \to W$ is an isomorphism of schemes over $B$, $W$ is smooth of relative dimension $\dim_B(G/L) + d_Z + 2 d_L$, and $\widetilde{\calS} \to \calS \cong W$ is a finite \'etale $W_0$-torsor. Moreover, whenever $\widetilde{\calS}$ carries regular ordered eigenvalues with pairwise invertible differences and an ordered eigenbundle decomposition of $\mathcal{O}^n$, each ordered eigenbundle projector of $X$ is regular on $\widetilde{\calS}$, and every $W_0$-invariant Lagrange polynomial in $X$ defines a regular projector on $W$.
\end{proposition}

\begin{proof}
Fix any geometric point $y \in \widetilde{\calS}(\bar{k})$ with image $x = (X, Y, Z) \in W(\bar{k})$. In left-translated tangent coordinates $(\xi_X, \xi_Y, \xi_Z) \in \mathfrak{g}^3$ (resp.\ $(\dot{X}, \dot{Y}, \dot{Z}) \in \mathfrak{g}^3$ in the Lie case), differentiating $[X, Y] = [X, Z] = 0$ yields
\[
(\Ad(Y^{-1}) - \id)\xi_X = (\Ad(X^{-1}) - \id)\xi_Y, \qquad (\Ad(Z^{-1}) - \id)\xi_X = (\Ad(X^{-1}) - \id)\xi_Z
\]
(resp.\ $[\dot{X}, Y] + [X, \dot{Y}] = 0$ and $[\dot{X}, Z] + [X, \dot{Z}] = 0$ in the Lie case). Projecting onto $\frakl$ annihilates the right-hand sides and forces $\xi_{X,\frakl} \in C_{\frakl}(Y, Z) = \frakz(\frakl)$ (dimension $d_Z$); projecting onto $\mathfrak{m}$, where $\Ad(X^{-1}) - \id$ (resp.\ $\mathrm{ad}(X)$) is invertible, uniquely determines $(\xi_{Y,\mathfrak{m}}, \xi_{Z,\mathfrak{m}})$ from $\xi_{X,\mathfrak{m}}$ while leaving $(\xi_{Y,\frakl}, \xi_{Z,\frakl}) \in \frakl^2$ free. Hence
\[
\dim_{\bar{k}} T_x W_{\bar{k}} \;\le\; d_Z + \dim\mathfrak{m} + 2 d_L \;=\; \dim_B(G/L) + d_Z + 2 d_L \;=\; \dim_y \widetilde{\calS}_{\bar{k}}.
\]
By~(ii), $d\tilde{\iota}_y$ is injective, so equality holds and the $2n^2$ scalar commutator equations have Jacobian rank $3\dim\mathfrak{g} - \dim\widetilde{\calS}$ at $x$. Selecting $3\dim\mathfrak{g} - \dim\widetilde{\calS}$ scalar commutator equations with independent differentials at $x$ cuts out a locally closed ambient subscheme $Z \subset G^3$ (resp.\ $\mathfrak{g}^3$) that is smooth over $B$ near $x$ of relative dimension $\dim\widetilde{\calS}$ and contains $W$ as a closed subscheme near $x$. Since $\tilde{\iota} : \widetilde{\calS} \to Z$ is a morphism between smooth $B$-schemes inducing an isomorphism on geometric tangent spaces at $y$, it is \'etale on an open neighborhood $V \ni y$. Because $\tilde{\iota}$ factors through $W \hookrightarrow Z$ and \'etale morphisms are flat and open, faithfully flat descent forces $W = Z$ on the open image $\tilde{\iota}(V) \ni x$. As $y$ was arbitrary and $\tilde{\iota}$ is surjective on geometric points, $W$ is smooth over $B$ and $\tilde{\iota}$ is \'etale. Since $W_0$ acts freely on $\widetilde{\calS}$, the finite \'etale quotient $\calS = \widetilde{\calS}/W_0$ is smooth over $B$, and the descended morphism $\iota : \calS \to W$ is an \'etale universally injective surjection, hence an isomorphism of schemes over $B$.
\end{proof}

\section{Type \texorpdfstring{$B_2 = C_2$}{B\_2 = C\_2} Universality over \texorpdfstring{$\Spec\Z[1/2]$}{Spec Z[1/2]} (Theorem~\ref{thm:B2})}
\label{sec:B2}

\subsection{Spectral Forcing for $\Sp_4$, $\fraksp_4$, and $\SO(Q_5)$}

\begin{lemma}[$\GL_2$-Levi Forcing in $\Sp_4$ and $\fraksp_4$ over $\Spec\Z{[1/2]}$]\label{lem:sp4-forcing}
Work over $\Spec\Z[1/2]$.
\begin{enumerate}
\item[(a)] Let $\calM_{\Sp_4} = \{(X, Y, Z) \in \Sp_4^3 : [X, Y] = [X, Z] = 0\}$, and let $W_{\Sp_4}^{\mathrm{gen}} \subset \calM_{\Sp_4}$ be the Zariski-open subscheme cut out by $X^2 \neq I_4$ and the existence of $8$ words $V_1, \dots, V_8$ in $\{Y, Z\}$ with invertible trace-Gram determinant $\Delta_{Y,Z} = \det(\tr(V_a V_b)) \in A^\times$. Let $\calS_{\Sp_4}$ be the smooth $\Z[1/2]$-scheme of relative dimension $15$ parameterizing pairs of complementary Lagrangian $2$-planes $(L_+, L_-)$ in $\mathcal{O}^4$ (equivalently, complementary symplectic rank-$2$ idempotents $P_+ + P_- = I_4$), a scalar $t \in \mathbb{G}_m \setminus \{\pm 1\}$, and $(Y, Z) \in C_{\Sp_4}(P_+)^2$ (whose relative centralizer splits as $\GL_2$ on framed ordered covers and geometric fibers) satisfying $\Delta_{Y,Z} \in A^\times$, modulo the free $\Z/2\Z$-action $(P_+, P_-, t, Y, Z) \mapsto (P_-, P_+, t^{-1}, Y, Z)$. Then the canonical morphism
\[
\iota_{\Sp_4} : \calS_{\Sp_4} \longrightarrow W_{\Sp_4}^{\mathrm{gen}}, \qquad [P_+, P_-, t, Y, Z] \longmapsto (t P_+ + t^{-1} P_-,\; Y,\; Z)
\]
is an isomorphism of schemes over $\Spec\Z[1/2]$. Let $\widetilde{\Gr}_2^{\mathrm{nd}}(5) \to \Gr_2^{\mathrm{nd}}(5)$ be the finite \'etale $\Z/2\Z$-orientation cover parameterizing a nondegenerate $2$-plane $\mathcal{P} \subset \mathcal{O}^5$ together with an ordering of its two isotropic lines (equivalently, via $\pi : \Sp_4 \twoheadrightarrow \SO(Q_5)$, an ordered pair of complementary Lagrangians $(L_+, L_-)$ in $\mathcal{O}^4$). Over $\widetilde{\Gr}_2^{\mathrm{nd}}(5)$, the ordered scheme $\widetilde{\calS}_{\Sp_4}$ is a smooth bundle with fiber $F := \{(t, Y, Z) : t \in \mathbb{G}_m \setminus \{\pm 1\},\; (Y, Z) \in \GL_2^2,\; \Delta_{Y,Z} \neq 0\}$; over any geometric point $\mathcal{P} \in \Gr_2^{\mathrm{nd}}(5)(\bar{k})$ (or after splitting the orientation cover), the ordered fiber is $F \sqcup F$, and the free $\Z/2\Z$-involution exchanges the two components while inverting $t \mapsto t^{-1}$. Consequently, the descended morphism $W_{\Sp_4}^{\mathrm{gen}} \cong \calS_{\Sp_4} \to \Gr_2^{\mathrm{nd}}(5)$ is smooth and surjective over $\Spec\Z[1/2]$ (by faithfully flat descent along $\widetilde{\Gr}_2^{\mathrm{nd}}(5) \to \Gr_2^{\mathrm{nd}}(5)$), with geometric fiber over each unoriented plane $\mathcal{P}$ isomorphic to a single copy of $F$.
\item[(b)] Similarly, for $\calM_{\fraksp_4} = \{(X, Y, Z) \in \fraksp_4^3 : [X, Y] = [X, Z] = 0\}$, the open subscheme $W_{\fraksp_4}^{\mathrm{gen}}$ cut out by $\det(X) \in A^\times$ and $8$-word trace-Gram nondegeneracy $\Delta_{Y,Z} \in A^\times$ is canonically isomorphic over $\Spec\Z[1/2]$ to the smooth $15$-dimensional $\Z/2\Z$-quotient $\calS_{\fraksp_4}$ parameterizing $[P_+, P_-, a, Y, Z]$ with $a \in \mathbb{G}_m$, $(Y, Z) \in \frakgl_2^2$, $X = a P_+ - a P_-$, and $\Z/2\Z$ acting by $(P_+, P_-, a) \mapsto (P_-, P_+, -a)$, projecting smoothly and surjectively onto $\Gr_2^{\mathrm{nd}}(5)$ with geometric fiber isomorphic to a single copy of $F_{\mathrm{Lie}} := \{(a, Y, Z) : a \in \mathbb{G}_m,\; (Y, Z) \in \frakgl_2^2,\; \Delta_{Y,Z} \neq 0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove (a); the proof of (b) uses the exact same trace-rank and Proposition~\ref{prop:smooth-slice} architecture with opposite eigenvalues $(a, a, -a, -a)$ ($a \neq 0$), Lie centralizer $\frakl = \frakgl_2$, $Y = \mathrm{diag}(\begin{psmallmatrix}1 & 1 \\ 0 & 1\end{psmallmatrix}, -\begin{psmallmatrix}1 & 0 \\ 1 & 1\end{psmallmatrix})$ and $Z = \mathrm{diag}(\begin{psmallmatrix}0 & 0 \\ 1 & 0\end{psmallmatrix}, -\begin{psmallmatrix}0 & 1 \\ 0 & 0\end{psmallmatrix})$ generating $M_2(\bar{k}) \oplus M_2(\bar{k})$ in every odd characteristic, and $(P_+, P_-, a) \mapsto (P_-, P_+, -a)$ on the orientation cover. At any geometric point $(X, Y, Z) \in W_{\Sp_4}^{\mathrm{gen}}(\bar{k})$ ($\mathrm{char}\,\bar{k} \neq 2$), eigenvalues of $X \in \Sp_4(\bar{k})$ come in reciprocal pairs $(\lambda, \lambda^{-1})$ with $\det X = 1$. Since $\Delta_{Y,Z} \neq 0$ for $8$ words in $C_{M_4(\bar{k})}(X)$, Lemma~\ref{lem:trace-rank} requires $\rank(\tr|_{C_{M_4}(X)}) \ge 8$. Check all possible spectral types with $X^2 \neq I_4$:
\begin{itemize}
\item Unipotent $\pm(I_4 + N)$ ($N \neq 0$) or mixed $(+1, -1)$ with at least one nontrivial Jordan block: Jordan partitions $(2,1,1)$, $(2,2)$, $(4)$ have trace ranks $5, 4, 1$, mixed $(2; 1, 1)$ has trace rank $1^2 + 2^2 = 5$, and mixed $(2; 2)$ on $(+1, -1)$ has trace rank $1^2 + 1^2 = 2$ (all $< 8$).
\item Semisimple or mixed $(1, 2, 1)$ (e.g., $\mathrm{diag}(t, 1, t^{-1}, 1)$, $t \neq \pm 1$): $\dim C_{M_4}(X) \le 1^2 + 2^2 + 1^2 = 6 < 8$.
\item Four distinct eigenvalues: $\dim C_{M_4}(X) = 4 < 8$.
\item Spectrum $(t, t, t^{-1}, t^{-1})$ with $t^2 \neq 1$: non-semisimple blocks $(2; 2)$ have trace rank $1^2 + 1^2 = 2 < 8$, while semisimple $(t, t, t^{-1}, t^{-1})$ achieves exact trace rank $2^2 + 2^2 = 8$.
\end{itemize}
Thus $X$ is uniquely forced to be semisimple of type $(t, t, t^{-1}, t^{-1})$ ($t^2 \neq 1$) with $L = C_{\Sp_4}(X) \cong \GL_2$ ($d_L = 4$, $d_Z = 1$). Over any algebraically closed field $\bar{k}$ ($\mathrm{char}\,\bar{k} \neq 2$), $\calS_{\Sp_4}(\bar{k})$ is nonempty: taking $Y = \mathrm{diag}(A, (A^T)^{-1})$ with $A = t\begin{psmallmatrix}1 & 1 \\ 0 & 1\end{psmallmatrix}$ ($t^2 \neq 1$) and $Z = \mathrm{diag}(B, (B^T)^{-1})$ with $B = \begin{psmallmatrix}1 & 0 \\ 1 & 1\end{psmallmatrix}$ separates the two $M_2$ blocks (since $t \neq t^{-1}$) and generates all of $M_2(\bar{k}) \oplus M_2(\bar{k})$ with nondegenerate trace form. The ordered cover $\widetilde{\calS}_{\Sp_4}$ is smooth of relative dimension $\dim(\Sp_4 / \GL_2) + 1 + 2\dim(\GL_2) = (10 - 4) + 1 + 8 = 15$, $\Ad(X^{-1}) - \id$ acts invertibly on $\mathfrak{m}$ by $t^{\pm 2} - 1 \neq 0$, and $d\tilde{\iota}_{\Sp_4, y}$ is injective. Proposition~\ref{prop:smooth-slice} (with $W_0 = \Z/2\Z$ acting freely on $\widetilde{\calS}_{\Sp_4}$, making $\widetilde{\calS}_{\Sp_4} \to \calS_{\Sp_4}$ a finite \'etale $\Z/2\Z$-torsor) yields the isomorphism $\iota_{\Sp_4} : \calS_{\Sp_4} \xrightarrow{\sim} W_{\Sp_4}^{\mathrm{gen}}$.

Finally, under the exterior-square isogeny $\pi : \Sp_4 \twoheadrightarrow \SO(Q_5)$ ($V_5 = \wedge^2 V_4 / \langle \omega \rangle$), $\pi(t P_+ + t^{-1} P_-)$ acts by $(t^2, t^{-2})$ on the nondegenerate $2$-plane $\mathcal{P} = \langle \wedge^2 L_+, \wedge^2 L_- \rangle \subset V_5$ and by $+1$ on $\mathcal{P}^\perp$; reversing $(L_+, L_-, t) \mapsto (L_-, L_+, t^{-1})$ preserves the unoriented $2$-plane $\mathcal{P}$ and reverses its orientation while inverting $t$, identifying the $\Z/2\Z$-quotient cleanly.
\end{proof}

\begin{lemma}[$(3, 1, 1)$ Anchor Forcing in $\SO(Q_5)$ over $\Spec\Z{[1/2]}$]\label{lem:so5-anchor}
Over $\Spec\Z[1/2]$, let $W_{\SO_5}^{\mathrm{gen}} \subset \{(H, Y, Z) \in \SO(Q_5)^3 : [H, Y] = [H, Z] = 0\}$ be the Zariski-open subscheme cut out by $\det(H + I_5) \in A^\times$, linear independence of $I_5, H, H^2$, and $11$-word trace-Gram nondegeneracy $\Delta_{Y,Z} \in A^\times$ in $M_5$. Then $W_{\SO_5}^{\mathrm{gen}}$ is canonically isomorphic over $\Spec\Z[1/2]$ to the smooth $15$-dimensional $\Z/2\Z$-quotient $\calS_{\SO_5} = \widetilde{\calS}_{\SO_5}/(\Z/2\Z)$ parameterizing unordered hyperbolic line pairs $\{L_+, L_-\}$ spanning a nondegenerate $2$-plane $\mathcal{P}_0 = L_+ \oplus L_- \subset \mathcal{O}^5$, a scalar $s \in \mathbb{G}_m \setminus \{\pm 1\}$ with $H = s P_{L_+} + s^{-1} P_{L_-} + P_{\mathcal{P}_0^\perp}$, and $(Y, Z) \in C_{\SO(Q_5)}(H)^2$ satisfying $\Delta_{Y,Z} \in A^\times$. The projection $W_{\SO_5}^{\mathrm{gen}} \to \Gr_2^{\mathrm{nd}}(5)$ is smooth and surjective, and the rank-$2$ orthogonal projector $P_0 = (s + s^{-1} - 2)^{-1}(H + H^{-1} - 2 I_5)$ onto $\mathcal{P}_0$ is regular on $W_{\SO_5}^{\mathrm{gen}}$.
\end{lemma}

\begin{proof}
At any geometric point $(H, Y, Z) \in W_{\SO_5}^{\mathrm{gen}}(\bar{k})$, $\det(H + I_5) \neq 0$ excludes $-1$ eigenvalues, and linear independence of $I_5, H, H^2$ implies $\deg \mu_H \ge 3$. Any unipotent $H = I_5 + N$ with $\deg \mu_H \ge 3$ has a Jordan partition $(3, 1, 1)$, $(3, 2)$, $(4, 1)$, or $(5)$, whose trace ranks are at most $1^2 + 2^2 = 5 < 11$ by Lemma~\ref{lem:trace-rank}. Any non-unipotent $H \in \SO(Q_5)(\bar{k})$ without $-1$ eigenvalues has a $+1$-eigenvalue and at least one reciprocal pair $(s, s^{-1})$ ($s^2 \neq 1$), hence at least $3$ distinct eigenvalues; among partitions of $5$ with $\ge 3$ parts, the unique maximizer of $\sum c_j^2$ is $(3, 1, 1)$, achieving $3^2 + 1^2 + 1^2 = 11$. By Lemma~\ref{lem:trace-rank}, $\Delta_{Y,Z} \neq 0$ forces $H$ to be semisimple of type $(s, s^{-1}, 1, 1, 1)$ ($s^2 \neq 1$), with centralizer $L = C_{\SO(Q_5)}(H) = \SO(\mathcal{P}_0) \times \SO(V_3)$ (since $s \neq s^{-1}$ forbids swapping the two isotropic lines of $\mathcal{P}_0$) of dimension $d_L = 4$ and center $\frakz(\frakl) = \frakso(\mathcal{P}_0)$ of dimension $d_Z = 1$, and forces the word algebra of $\{Y, Z\}$ to equal $C_{M_5}(H)$, whence $C_{\frakl}(Y, Z) = \frakz(\frakl)$. Over every algebraically closed field $\bar{k}$ ($\mathrm{char}\,\bar{k} \neq 2$), every geometric fiber is nonempty: on $\mathcal{P}_0 \oplus V_3$ with $Q_3 = \begin{psmallmatrix}0&1&0\\1&0&0\\0&0&1\end{psmallmatrix}$, taking $Y|_{\mathcal{P}_0} = \mathrm{diag}(a, a^{-1})$ ($a^2 \neq 1$, $a \neq 1$) and $Y|_{V_3} = U(1)$, $Z|_{\mathcal{P}_0} = I_2$, $Z|_{V_3} = U(1)^T$ where $U(1) = \begin{psmallmatrix}1 & -1/2 & 1 \\ 0 & 1 & 0 \\ 0 & -1 & 1\end{psmallmatrix} \in \SO(Q_3)(\bar{k})$ generates $\bar{k} \oplus \bar{k} \oplus M_3(\bar{k})$ (dimension $11$, nondegenerate trace form) in every odd characteristic. The ordered cover $\widetilde{\calS}_{\SO_5}$ carries regular ordered eigenvalues $(s, s^{-1}, 1)$ with pairwise invertible differences and is smooth of relative dimension $(10 - 4) + 1 + 8 = 15$, $\Ad(H^{-1}) - \id$ acts invertibly on $\mathfrak{m}$ by $s^{\pm 1} - 1, s^{\pm 2} - 1 \neq 0$, and $d\tilde{\iota}_y$ is injective. Applying Proposition~\ref{prop:smooth-slice} (with $W_0 = \Z/2\Z$ swapping $(L_+, L_-, s) \mapsto (L_-, L_+, s^{-1})$) yields $\calS_{\SO_5} \xrightarrow{\sim} W_{\SO_5}^{\mathrm{gen}}$, regularity of the $\Z/2\Z$-invariant projector $P_0 = (s + s^{-1} - 2)^{-1}(H + H^{-1} - 2 I_5)$, and smooth surjectivity onto $\Gr_2^{\mathrm{nd}}(5)$.
\end{proof}

\begin{lemma}[Anticommuting-Lift Axial Involutions in $\SO(Q_3)$ over $\Spec\Z{[1/2]}$]\label{lem:so3-axial}
Work over $\Spec\Z[1/2]$ and identify $\SO(Q_3) \cong \PGL_2$ via the conjugation action of $\SL_2$ on $\fraksl_2$ preserving $Q_3(A) = -\det(A)$. For any finite simple graph $B$ with no isolated vertices, let $\Rep^{\mathrm{anti}}(A_B, \SO(Q_3)) \subset \Rep(A_B, \SO(Q_3))$ be the clopen subscheme on which, for every edge $\{u, v\} \in E(B)$, any \'etale-local $\SL_2$-lifts $\tilde{X}_u, \tilde{X}_v$ satisfy $\tilde{X}_u \tilde{X}_v = -\tilde{X}_v \tilde{X}_u$ (this sign $\in \{\pm 1\}$ is independent of lift choices). Then over any $\Z[1/2]$-algebra $A$:
\begin{enumerate}
\item[(a)] Every vertex $v \in V(B)$ has $\tr(\tilde{X}_v) = 0$ scheme-theoretically (since $\tilde{X}_u \tilde{X}_v = -\tilde{X}_v \tilde{X}_u$ and $\tilde{X}_u \in \SL_2$ imply $\tr(\tilde{X}_v) = \tr(\tilde{X}_u \tilde{X}_v \tilde{X}_u^{-1}) = -\tr(\tilde{X}_v)$, hence $\tr(\tilde{X}_v) = 0$ as $2 \in A^\times$), so $X_v$ is the axial involution $g_{L_v} = -I_3 + 2 P_{L_v}$ determined by a unique $Q_3$-non-isotropic rank-$1$ direct summand $L_v \subset A^3$.
\item[(b)] For locally generated $L_u = A u$, $L_v = A v$ ($u^T Q_3 u, v^T Q_3 v \in A^\times$),
\[
g_u g_v - g_v g_u \;=\; 4(u^T Q_3 u)^{-1}(v^T Q_3 v)^{-1}(u^T Q_3 v)(u v^T - v u^T) Q_3.
\]
On the Zariski-open locus where $L_u \neq L_v$ (i.e.\ $u \wedge v$ generates a rank-$1$ direct summand of $\wedge^2 A^3$), $[g_u, g_v] = 0$ is scheme-theoretically equivalent over $A$ to $u^T Q_3 v = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\SL_2 \to \PGL_2$ is a central $\mu_2$-torsor, for any commuting pair $(X_u, X_v)$ the commutator $\tilde{X}_u \tilde{X}_v \tilde{X}_u^{-1} \tilde{X}_v^{-1} \in \mu_2(A)$ is independent of local lifts and locally constant on $\Spec A$, cutting out the clopen all-$(-1)$ sector. Part~(a) follows immediately because every vertex has a neighbor and $2 \in A^\times$; the resulting trace-zero element $\tilde{X}_v \in \fraksl_2(A)$ satisfies $Q_3(\tilde{X}_v) = -\det(\tilde{X}_v) = -1 \in A^\times$ and spans a $Q_3$-non-isotropic line $L_v \subset \fraksl_2 \otimes A$ descending across the $\mu_2$-cover. Conversely, any $Q_3$-non-isotropic line $L_v = A u_v$ admits an \'etale-local trace-zero $\SL_2$-lift $\tilde{X}_v$ (rescaling $u_v$ so $-\det(\tilde{X}_v) = -1$) whose image in $\SO(Q_3)$ is $g_{u_v}$, and orthogonal distinct lines give anticommuting lifts since polarizing $A^2 = -\det(A) I_2 = Q_3(A) I_2$ on traceless $2 \times 2$ matrices gives $\tilde{X}_u \tilde{X}_v + \tilde{X}_v \tilde{X}_u = 2 B_{Q_3}(\tilde{X}_u, \tilde{X}_v) I_2 = 0$. Part~(b) is a direct matrix expansion, and on the open where some $2 \times 2$ minor of $[u, v]$ is a unit in $A$, the matrix $(u v^T - v u^T) Q_3$ has a unit entry, so $g_u g_v - g_v g_u = 0 \iff u^T Q_3 v = 0$ over $A$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B2}: Cloned-Anchor Two-Mediator Incidence in $\Gr_2^{\mathrm{nd}}(5)$}

\begin{proof}[Proof of Theorem~\ref{thm:B2}]
Let $S = \Spec R$ be any nonempty affine finite-type $\Z[1/2]$-scheme. Apply Cartwright's Theorem~\cite[Theorem~5.3]{Car15} to $R$ to obtain a simple rank-$3$ matroid $M$ whose framed realization scheme $\calR(M) \subset \A^N_R$ is smooth and surjective over $S$, with connected bipartite girth-$\ge 6$ point-line incidence graph $B(M) = (P \sqcup L, E)$ (having no isolated vertices).

\medskip\noindent\textbf{Part (a): $\SO(Q_5)$ over $\Spec\Z{[1/2]}$.}
Construct the stretched anchor-tree graph $\Gamma_{\SO_5}$ on $B(M)$ by attaching a $(3, 1, 1)$ anchor $h_v$ (with two anchor pendants $hy_v, hz_v$) to each $v \in V(B(M))$ and connecting $h_u, h_w$ along a spanning tree of $B(M)$ by $3$-edge paths $h_u - a_1 - a_2 - h_w$ (each $a_i$ with two anchor pendants); $\Gamma_{\SO_5}$ is connected, bipartite, and of girth $\ge 6$. Impose the forcing open of Lemma~\ref{lem:so5-anchor} on every anchor triple $(H_t, HY_t, HZ_t)$, yielding a regular rank-$2$ orthogonal projector $P_{0,t}$ onto a nondegenerate $2$-plane $\mathcal{P}_{0,t} \subset A^5$ and rank-$3$ orthogonal complement $V_{3,t} = \mathcal{P}_{0,t}^\perp$. Imposing $\det(I_5 - (P_{0,t} - P_{0,t'})^2) \in A^\times$ along every anchor-tree edge forces $P_{0,t} = P_{0,t'} = P_0$ scheme-theoretically by Lemma~\ref{lem:idem-rigidity}(a), giving a single shared decomposition $\mathcal{P}_0 \oplus V_3$. Every base vertex $X_v \in \SO(Q_5)$ commutes with $H_{h_v}$, hence lies in $C_{\SO(Q_5)}(H_{h_v}) = \SO(\mathcal{P}_0) \times \SO(V_3)$. Restrict to the clopen-in-open locus where the $\SO(V_3)$-components $\{X_v|_{V_3}\}_{v \in V(B(M))}$ lie in the anticommuting-lift sector $\Rep^{\mathrm{anti}}(A_{B(M)}, \SO(V_3))$ of Lemma~\ref{lem:so3-axial} with $L_p \neq L_\ell$ on all edges, and the frame-normalized configuration $(L_p, L_\ell^\perp)$ lies in $\calR(M)$ (while keeping the smooth $\SO(\mathcal{P}_0)$-factors free), yielding a Zariski-open subscheme $U \subset \Rep(A_{\Gamma_{\SO_5}}, \SO(Q_5))$. Let $\mathcal{T}_5 \to \Gr_2^{\mathrm{nd}}(5)$ be the smooth $\mathrm{O}(Q_2) \times \mathrm{O}(Q_3)$-isometry frame torsor parameterizing isometries $(\mathcal{O}^2, Q_2) \oplus (\mathcal{O}^3, Q_3) \xrightarrow{\sim} (\mathcal{P}_0, Q_5|_{\mathcal{P}_0}) \oplus (V_3, Q_5|_{V_3})$. Both the centralizer $\SO(\mathcal{P}_0) \times \SO(V_3)$ and the anticommuting-lift sector $\Rep^{\mathrm{anti}}(A_{B(M)}, \SO(V_3))$ are strictly invariant under both components of the frame-change group $\mathrm{O}(Q_2) \times \mathrm{O}(Q_3)$ (since $\mathrm{O}(Q_3) = \SO(Q_3) \times \{\pm I_3\}$ acts on $\SO(Q_3)$ and $\PP(V_3)$ via $\SO(Q_3)$, preserving orthogonality and the central $\mu_2$-commutator sign). Over every geometric point $s \in S$, any realization in $\calR(M)(\overline{k(s)})$ can be translated by a generic $g \in \PGL_3(\overline{k(s)})$ so that all point lines and line normals of $B(M)$ are $Q_3$-non-isotropic and pairwise distinct (a nonempty open in $\PGL_3(\overline{k(s)})$); descending along the $\mathrm{O}(Q_2) \times \mathrm{O}(Q_3)$-torsor $\mathcal{T}_5 \to \Gr_2^{\mathrm{nd}}(5)$ gives a smooth surjective morphism $U \to \calR(M) \to S$ over $\Spec\Z[1/2]$.

\medskip\noindent\textbf{Parts (b) and (c): $\Sp_4$ and $\fraksp_4 \cong \frakso(Q_5)$ over $\Spec\Z{[1/2]}$.}
We build the \emph{cloned-anchor two-mediator graph} $\Gamma_{B_2}(M)$ from $B(M) = (P \sqcup L, E)$:
\begin{enumerate}
\item Introduce four anchor vertices $P_0, P_0^*, P_0', M_{00'}$ with edges $P_0 - P_0^*$ and $P_0 - M_{00'} - P_0'$.
\item For each line vertex $\ell \in L$, add a vertex $L_\ell$ adjacent to the clone $P_0^*$ (edge $P_0^* - L_\ell$).
\item For each point vertex $p \in P$, add a vertex $P_p$ and two private mediators $M_{p,0}, M_{p,0'}$ with paths $P_0 - M_{p,0} - P_p$ and $P_0' - M_{p,0'} - P_p$.
\item For each incidence $(p, \ell) \in E$, add a private mediator $M_{p,\ell}$ with path $P_p - M_{p,\ell} - L_\ell$.
\item Attach two pendant vertices $y_v, z_v$ to every core vertex $v$ of steps~(1)--(4).
\end{enumerate}
\emph{Graph invariants:} Coloring $\{P_0, P_0'\} \cup \{P_p\} \cup \{L_\ell\}$ with color~$0$ and $\{P_0^*, M_{00'}\} \cup \{M_{p,0}, M_{p,0'}, M_{p,\ell}\}$ with color~$1$ shows the core graph is connected and bipartite. Every color-$1$ vertex has neighborhood either $\{P_0\} \cup \{L_\ell\}$ (for $P_0^*$) or a distinct pair of color-$0$ vertices; hence no two color-$0$ vertices share two common color-$1$ neighbors, so the core graph has \emph{no $4$-cycles} and exact girth $6$ (cloning $P_0 \to P_0^*$ eliminates the $5$-cycle $P_0 - M_{p,0} - P_p - M_{p,\ell} - L_\ell - P_0$). Attaching pendants preserves connectivity, bipartiteness, and girth $6$.

Impose the forcing open of Lemma~\ref{lem:sp4-forcing}(a) (resp.\ (b) for $\fraksp_4$) on every core star $(X_v, Y_v, Z_v)$. Every core vertex $v$ carries a regular rank-$2$ orthogonal projector $\Pi_v \in \mathrm{End}(A^5)$ onto a nondegenerate $2$-plane $\mathcal{P}_v \subset A^5$ (via $\pi : \Sp_4 \twoheadrightarrow \SO(Q_5)$ or $\fraksp_4 \cong \frakso(Q_5)$). We establish the exact scheme-theoretic edge equivalence in three steps:
\begin{enumerate}
\item[(i)] For any core edge $\{u, v\}$, $[X_u, X_v] = 0$ implies $[\pi(X_u), \pi(X_v)] = 0$, and since $\Pi_v = (t_v^2 + t_v^{-2} - 2)^{-1}(\pi(X_v) + \pi(X_v)^{-1} - 2 I_5)$ (resp.\ $\Pi_v = (4a_v^2)^{-1} \pi(X_v)^2$) is a regular polynomial in $\pi(X_v)$, this implies $[\Pi_u, \Pi_v] = 0$.
\item[(ii)] Impose $\det(I_5 - (\Pi_{P_0} - \Pi_{P_0^*})^2) \in A^\times$ on the clone edge $P_0 - P_0^*$ (forcing $\Pi_{P_0^*} = \Pi_{P_0}$ scheme-theoretically by Lemma~\ref{lem:idem-rigidity}(a)) and $\det(I_5 - \Pi_u \Pi_v) \in A^\times$ on every other core edge $\{u, v\}$ (forcing $\Pi_u \Pi_v = 0$, i.e.\ $\mathcal{P}_u \perp \mathcal{P}_v$, scheme-theoretically by Lemma~\ref{lem:idem-rigidity}(b)).
\item[(iii)] \emph{Converse lift to $\Sp_4$ and $\fraksp_4$:} Over any local $\Z[1/2]$-algebra $A$, if $\mathcal{P}_u = \mathcal{P}_v$, then $X_u$ and $X_v$ lie in the same rank-$1$ torus $\mathrm{Spin}(\mathcal{P}_u) \subset \mathrm{Spin}(Q_5) \cong \Sp_4$ (resp.\ the $1$-dimensional line $\frakso(\mathcal{P}_u)$) and hence commute; if $\mathcal{P}_u \perp \mathcal{P}_v$, then choosing an orthogonal basis $e_1, e_2 \in \mathcal{P}_u$ and $e_3, e_4 \in \mathcal{P}_v$ in the Clifford algebra $\mathrm{Cl}(Q_5)$ over $A$, the bivectors $e_1 e_2$ and $e_3 e_4$ commute ($(e_1 e_2)(e_3 e_4) = (-1)^4 (e_3 e_4)(e_1 e_2) = (e_3 e_4)(e_1 e_2)$), so $X_u \in A \cdot 1 + A \cdot e_1 e_2$ and $X_v \in A \cdot 1 + A \cdot e_3 e_4$ commute scheme-theoretically in $\mathrm{Spin}(Q_5) \cong \Sp_4$ (and identically in $\frakso(Q_5) \cong \fraksp_4$).
\end{enumerate}

Now restrict to the Zariski-open locus where: (1) $\mathcal{P}_0 + \mathcal{P}_0'$ is a nondegenerate rank-$3$ summand $W \subset A^5$ whose rank-$1$ intersection $L_4 := \mathcal{P}_0 \cap \mathcal{P}_0'$ is $Q_5$-non-isotropic (so $M_{00'} \perp \mathcal{P}_0, \mathcal{P}_0'$ forces $M_{00'} = W^\perp$); (2) for each $p \in P$, $\mathcal{P}_0 + \mathcal{P}_p$ and $\mathcal{P}_0' + \mathcal{P}_p$ are nondegenerate rank-$3$ summands and the projection $\mathcal{P}_p \to A^5 / W$ has \emph{rank at least $1$} (its $2 \times 2$ coordinate matrix over any local ring $A$ contains a unit entry, i.e., $\mathcal{P}_p \not\subset W$ on every geometric fiber); (3) for each $(p, \ell) \in E$, $\mathcal{P}_p + \mathcal{P}_\ell$ is a nondegenerate rank-$3$ summand; and (4) the decoded point-line configuration $(a_p, v_\ell)$ in $\PP(V_3)$ (constructed locally below) lies in the unframed exact matroid-realization open $\PGL_3 \cdot \calR(M)$ (cut out inside the positive-incidence locus by nonvanishing of the finitely many basis and non-incidence minors of $M$, enforcing distinctness of all point and line labels and general position of the reference frame).

Over any local ring $A$, let $V_3 := \mathcal{P}_0^\perp$ (so $A^5 = \mathcal{P}_0 \oplus V_3$ with $\mathcal{P}_0 = L_4 \oplus L_5$, where $L_5 := L_4^\perp \cap \mathcal{P}_0$ is non-isotropic). Since $\mathcal{P}_\ell \perp \mathcal{P}_0^* = \mathcal{P}_0$, each $\mathcal{P}_\ell$ is a nondegenerate rank-$2$ summand of $V_3$ (equivalently a non-isotropic line in $\PP(V_3)^\vee$). For each $p \in P$, choosing a unit pivot in the $2 \times 2$ matrix of $\mathcal{P}_p \to A^5 / W$ splits $\mathcal{P}_p = A v_1 \oplus A v_2$ with the image of $v_2$ unimodular in $A^5/W$, so any rank-$1$ direct summand of $\mathcal{P}_p$ contained in $\ker(\mathcal{P}_p \to A^5/W)$ must equal $A v_1$ (after clearing $v_2$). Since the mediators $M_{p,0} = (\mathcal{P}_0 + \mathcal{P}_p)^\perp$ and $M_{p,0'} = (\mathcal{P}_0' + \mathcal{P}_p)^\perp$ supply the rank-$1$ direct summands $\mathcal{P}_p \cap \mathcal{P}_0$ and $\mathcal{P}_p \cap \mathcal{P}_0'$ inside $\ker(\mathcal{P}_p \to A^5/W)$, they coincide and equal $\mathcal{P}_0 \cap \mathcal{P}_0' = L_4$, forcing $\mathcal{P}_p = L_4 \oplus \langle u_p \rangle$ for a unique rank-$1$ direct summand $\langle u_p \rangle \subset V_3 \oplus L_5$ over $A$. Finally, for each $(p, \ell) \in E$, the mediator $M_{p,\ell} = (\mathcal{P}_p + \mathcal{P}_\ell)^\perp$ forces $\mathcal{P}_p + \mathcal{P}_\ell$ to have rank~$3$, which in coordinates $u_p = (a_p, \epsilon_p) \in V_3 \oplus L_5$ and $\mathcal{P}_\ell = v_\ell^\perp \cap V_3$ is scheme-theoretically equivalent to the two linear equations $\epsilon_p = 0$ and $v_\ell^T Q_3 a_p = 0$. Since every $p \in P$ has degree $\ge 1$ in $B(M)$, the repeated equations $\epsilon_p = 0$ generate the exact same ideal $(\epsilon_p)$ as a single equation, forcing $u_p = a_p \in \PP(V_3)$ and $v_\ell^T Q_3 a_p = 0$ for every $(p, \ell) \in E$.

To establish smoothness and surjectivity onto $S$ explicitly for variable anchors, construct the $10$-dimensional smooth anchor parameter scheme $\mathcal{A}$ over $\Spec\Z[1/2]$ in three steps: (a)~choose $\mathcal{P}_0 \in \Gr_2^{\mathrm{nd}}(5)$ (relative dim~$6$); (b)~choose a non-isotropic line $L_4 \subset \mathcal{P}_0$ (relative dim~$1$); and (c)~choose a second nondegenerate $2$-plane $\mathcal{P}_0' \ni L_4$ such that $W := \mathcal{P}_0 + \mathcal{P}_0'$ is nondegenerate of rank~$3$ (relative dim~$3$; total relative dim~$10$). Since $A^5 = \mathcal{P}_0 \oplus V_3$ ($V_3 := \mathcal{P}_0^\perp$) and $W \supset \mathcal{P}_0$ has rank~$3$, the intersection $L_W := W \cap V_3$ is a rank-$1$ direct summand of $V_3$, canonically identified with the image of $\mathcal{P}_0'$ under the orthogonal projection $A^5 \to V_3$ along $\mathcal{P}_0$. For any $\mathcal{P}_p = L_4 \oplus \langle a_p \rangle$ with $a_p \in \PP(V_3)$, because $L_4 \subset W$ and $A^5/W \cong V_3 / L_W$, the unit-pivot condition~(2) that $\mathcal{P}_p \to A^5/W$ have rank $\ge 1$ holds over a local ring $A$ if and only if $a_p$ has unimodular image in $V_3 / L_W$, i.e., if and only if $\langle a_p \rangle \neq W \cap V_3$ in $\PP(V_3)$ on every geometric fiber. Let $\mathcal{T}_{\mathcal{A}} \to \mathcal{A}$ be the smooth $\mathrm{O}(Q_3)$-isometry frame torsor trivializing $(V_3, Q_5|_{V_3}) \xrightarrow{\sim} (\mathcal{O}^3, Q_3)$ (note that $\mathcal{P}_0$ is unoriented, so the orthogonal frame bundle of $V_3$ is an $\mathrm{O}(Q_3)$-torsor rather than an $\SO(Q_3)$-torsor). Over $\mathcal{T}_{\mathcal{A}}$, form the unframed incidence scheme $\mathcal{T}_{\mathcal{A}} \times_{\Z[1/2]} (\PGL_3 \times_{\Z[1/2]} \calR(M))$ (with $\mathrm{O}(Q_3)$ acting freely on $\mathcal{T}_{\mathcal{A}}$ and via $\mathrm{O}(Q_3) \to \PGL_3$ on the left factor, leaving $\calR(M)$ strictly invariant), restricted to the open locus where all $a_p, v_\ell$ are $Q_3$-non-isotropic, $\langle a_p \rangle \neq W \cap V_3$ (avoiding the relative projectivization of the rank-$1$ summand $W \cap V_3 \subset V_3$), and all $2$-planes $\mathcal{P}_p = L_4 \oplus \langle a_p \rangle$, $\mathcal{P}_\ell = v_\ell^\perp \cap V_3$ and $3$-spaces $\mathcal{P}_0 + \mathcal{P}_p$, $\mathcal{P}_0' + \mathcal{P}_p$, $\mathcal{P}_p + \mathcal{P}_\ell$ are nondegenerate. Over every geometric point of $\mathcal{T}_{\mathcal{A}} \times S$, each condition (including $g \cdot \langle a_p \rangle \neq W \cap V_3$) cuts out a nonempty Zariski-open subset of the irreducible variety $\PGL_3(\overline{k(s)})$, so their finite intersection is nonempty. Every condition is intrinsic to $(V_3, Q_5|_{V_3})$ and therefore strictly invariant under both components of $\mathrm{O}(Q_3) = \SO(Q_3) \times \{\pm I_3\}$; descending along the $\mathrm{O}(Q_3)$-torsor $\mathcal{T}_{\mathcal{A}} \to \mathcal{A}$ yields a smooth surjective scheme $\mathcal{C}^\circ \to \calR(M) \to S$ canonically isomorphic over every local $\Z[1/2]$-algebra $A$ to the configuration of core $2$-planes satisfying~(1)--(4) (with $\mathcal{P}_0^* = \mathcal{P}_0$ and all mediators $M_{00'}, M_{p,0}, M_{p,0'}, M_{p,\ell}$ uniquely determined as orthogonal complements). Pulling back the smooth surjective star bundles $W_{\Sp_4}^{\mathrm{gen}} \to \Gr_2^{\mathrm{nd}}(5)$ (resp.\ $W_{\fraksp_4}^{\mathrm{gen}} \to \Gr_2^{\mathrm{nd}}(5)$) of Lemma~\ref{lem:sp4-forcing} at every core vertex yields a canonical isomorphism onto $U$ and hence a smooth surjective morphism $U \to \mathcal{C}^\circ \to \calR(M) \to S$ over $\Spec\Z[1/2]$.
\end{proof}

\section{Higher Split Classical Universality over \texorpdfstring{$\Spec\Z[1/2]$}{Spec Z[1/2]} (Theorem~\ref{thm:higher})}
\label{sec:higher}

\subsection{Hyperbolic $\GL_3$-Levi Anchor Forcing and Base Projector Stars}

\begin{lemma}[Hyperbolic $\GL_3$-Levi Anchor Forcing in $\Sp_{2m}$ and $\SO(Q_n)$]\label{lem:gl3-levi}
Let $m \ge 3$ and $G \in \{\Sp_{2m}, \SO(Q_{2m}), \SO(Q_{2m+1})\}$ over $\Spec\Z[1/2]$ (with $n = 2m$ or $2m+1$). Let $\calM_{\mathrm{Levi}, G} = \{(H, Y, Z) \in G^3 : [H, Y] = [H, Z] = 0\}$, and let $W_{\mathrm{Levi}, G}^{\mathrm{gen}} \subset \calM_{\mathrm{Levi}, G}$ be the Zariski-open subscheme cut out by:
\begin{enumerate}
\item[(L0)] $\det(H^2 - I_{2m}) \in A^\times$ if $n = 2m$; $\rank(H - I_{2m+1}) = 2m$ and $\det(H + I_{2m+1}) \in A^\times$ if $n = 2m + 1$;
\item[(L1)] $I_n, H, \dots, H^{2m-5}$ are linearly independent if $n = 2m$ (resp.\ $I_n, H, \dots, H^{2m-4}$ if $n = 2m + 1$);
\item[(L2)] there exist $2m + 12$ (resp.\ $2m + 13$) words in $\{Y, Z\}$ with invertible trace-Gram determinant $\Delta_{Y,Z} \in A^\times$ in $M_n$.
\end{enumerate}
Then $W_{\mathrm{Levi}, G}^{\mathrm{gen}}$ is canonically isomorphic over $\Spec\Z[1/2]$ to the smooth finite \'etale quotient $\calS_{\mathrm{Levi}, G} = \widetilde{\calS}_{\mathrm{Levi}, G} / W_0$ (where $W_0 = (\Z/2\Z) \times ((\Z/2\Z)^{m-3} \rtimes S_{m-3})$ acts freely by swapping $(L_+, L_-)$ and permuting/swapping the $m-3$ complementary hyperbolic pairs $(L_{j+}, L_{j-})$) parameterizing triples $(H, Y, Z)$ with $H$ semisimple of the form $H = a P_+ + a^{-1} P_- + \sum_{j=4}^m (b_j P_{j+} + b_j^{-1} P_{j-}) [+ P_1]$ ($a, a^{-1}, b_j, b_j^{-1}$ pairwise distinct and $\neq \pm 1$) and $(Y, Z) \in C_G(H)^2$ (whose relative centralizer splits as $\GL_3 \times \mathbb{G}_m^{m-3}$ on framed ordered covers and geometric fibers) satisfying~(L2). For the Lie algebra $\mathfrak{g} \in \{\fraksp_{2m}, \frakso(Q_{2m}), \frakso(Q_{2m+1})\}$, replacing~(L0) by $\det(H) \in A^\times$ (even) or $\rank(H) = 2m$ (odd), $W_{\mathrm{Levi}, \mathfrak{g}}^{\mathrm{gen}}$ is canonically isomorphic to $\calS_{\mathrm{Levi}, \mathfrak{g}} = \widetilde{\calS}_{\mathrm{Levi}, \mathfrak{g}}/W_0$ parameterizing triples with $H = a P_+ - a P_- + \sum_{j=4}^m (b_j P_{j+} - b_j P_{j-})$ ($a, -a, b_j, -b_j$ pairwise distinct and $\neq 0$, annihilating the $0$-eigenline in odd dimension) and $(Y, Z) \in C_{\mathfrak{g}}(H)^2$ (split model $\frakgl_3 \times \mathbb{G}_a^{m-3}$ on framed ordered covers and geometric fibers) satisfying~(L2), with $W_0$ acting by sign flips and permutations.
\end{lemma}

\begin{proof}
At any geometric point $(H, Y, Z) \in W_{\mathrm{Levi}, G}^{\mathrm{gen}}(\bar{k})$, (L0) excludes all $-1$ eigenvalues and forces $\dim \ker(H - I_n) = 0$ (for $n = 2m$) or $1$ (for $n = 2m + 1$). In the odd-dimensional case, the generalized $+1$-primary block therefore consists of a \emph{single} Jordan block of odd size $s \ge 1$, whose Jordan columns $d_1, \dots, d_s$ all have length $1$ (contributing $0$ to the excess $\sum c(c-1)$). All non-$1$ eigenvalues occur in strictly distinct reciprocal pairs $(\lambda, \lambda^{-1})$ ($\lambda \neq \lambda^{-1}$). Choose one representative from each reciprocal Jordan-column pair, with column lengths $c_1, \dots, c_r$ (so $2\sum_{i=1}^r c_i = n - s$, with $s = 0$ for $n = 2m$ and odd $s \ge 1$ for $n = 2m + 1$). Condition~(L1) gives $s + 2r = \deg \mu_H \ge n - 4$, so $2\sum_{i=1}^r (c_i - 1) = (n - s) - 2r \le 4$, hence $\sum_{i=1}^r (c_i - 1) \le 2$ (and the identical argument holds for opposite pairs $(\lambda, -\lambda)$ and the $0$-primary block in $\frakso(Q_{2m+1})$). Consequently,
\[
\dim_{\bar{k}} C_{M_n(\bar{k})}(H) - n \;=\; 2 \sum_{i=1}^r c_i (c_i - 1) \;\le\; 2 \cdot 3 \cdot 2 \;=\; 12,
\]
with equality if and only if $\sum_{i=1}^r (c_i - 1) = 2$ with a single $c_i = 3$ and all other $c_i = 1$, giving $\dim C_{M_n}(H) = 2m + 12$ (even) or $2m + 13$ (odd). Condition~(L2) and Lemma~\ref{lem:trace-rank} then force $\rank(\tr|_{C_{M_n}(H)}) = \dim C_{M_n}(H)$, which forces $H$ to be \emph{semisimple}; in particular, the single Jordan block on the $+1$-primary space (resp.\ $0$-primary space in $\frakso(Q_{2m+1})$) must have size $s = 1$, establishing the exact hyperbolic $\GL_3$-Levi spectral type. Nonemptiness of geometric fibers holds by taking $Y = \mathrm{diag}(t(I_3 + E_{12} + E_{23}), t^{-1}(I_3 + E_{12} + E_{23})^{-T}, \eta_4, \eta_4^{-1}, \dots[, 1])$ and $Z = \mathrm{diag}(I_3 + E_{21} + E_{32}, (I_3 + E_{21} + E_{32})^{-T}, 1, \dots, 1)$ with $t^2 \neq 1$ and pairwise distinct $\eta_j, \eta_j^{-1} \notin \{1, t, t^{-1}\}$, whose minimal-polynomial factors separate every block via the Chinese remainder theorem (and in the Lie case, taking $Y = \mathrm{diag}(I_3 + E_{12} + E_{23}, -(I_3 + E_{12} + E_{23})^T, \eta_4, -\eta_4, \dots[, 0])$ with pairwise distinct $\eta_j, -\eta_j \notin \{0, \pm 1\}$ and $Z = \mathrm{diag}(E_{21} + E_{32}, -(E_{21} + E_{32})^T, 0, \dots, 0)$, where the empty word $I_n$ recovers the $0$-eigenline projector by subtraction).

The ordered parameter scheme $\widetilde{\calS}_{\mathrm{Levi}, G}$ (resp.\ $\widetilde{\calS}_{\mathrm{Levi}, \mathfrak{g}}$) is smooth of relative dimension $\dim(G / L) + (m - 2) + 2\dim(L)$ (where $L = \GL_3 \times \mathbb{G}_m^{m-3}$ has $d_L = m + 6$ and $d_Z = m - 2$), $\Ad(H^{-1}) - \id$ (resp.\ $\mathrm{ad}(H)$) is invertible on $\mathfrak{m}$, and $d\tilde{\iota}_y$ is injective; Proposition~\ref{prop:smooth-slice} immediately yields the scheme isomorphism $\calS_{\mathrm{Levi}, G} \xrightarrow{\sim} W_{\mathrm{Levi}, G}^{\mathrm{gen}}$ (and $\calS_{\mathrm{Levi}, \mathfrak{g}} \xrightarrow{\sim} W_{\mathrm{Levi}, \mathfrak{g}}^{\mathrm{gen}}$) over $\Spec\Z[1/2]$.
\end{proof}

\begin{lemma}[$(n-2, 1, 1)$ Base Projector-Star Forcing over $\Spec\Z{[1/2]}$]\label{lem:base-star}
Let $G \in \{\Sp_{2m}, \SO(Q_{2m}), \SO(Q_{2m+1})\}$ ($m \ge 3$, $n \ge 6$) over $\Spec\Z[1/2]$. Let $W_{\mathrm{proj}, G}^{\mathrm{gen}} \subset \{(X, Y, Z) \in G^3 : [X, Y] = [X, Z] = 0\}$ be the Zariski-open subscheme cut out by: (O0) $\det(X + I_n) \in A^\times$ and $X \neq I_n$ (plus $I_n, X, X^2$ linearly independent when $n = 6$); and (O1) $(n - 2)^2 + 2$ words in $\{Y, Z\}$ with invertible trace-Gram determinant in $M_n$. Then $W_{\mathrm{proj}, G}^{\mathrm{gen}}$ is canonically isomorphic over $\Spec\Z[1/2]$ to the smooth $\Z/2\Z$-quotient $\calS_{\mathrm{proj}, G}$ parameterizing hyperbolic line pairs $(L, L^*)$ (rank-$1$ projectors $P, P^*$ with $P P^* = 0$), a scalar $\lambda \in \mathbb{G}_m \setminus \{\pm 1\}$, and $(Y, Z) \in C_G(X)^2$ satisfying~(O1), with $X = \lambda P + \lambda^{-1} P^* + (I_n - P - P^*)$. For $\mathfrak{g} \in \{\fraksp_{2m}, \frakso(Q_n)\}$, replacing~(O0) by $X \neq 0$ (plus $I_6, X, X^2$ linearly independent when $n = 6$), $W_{\mathrm{proj}, \mathfrak{g}}^{\mathrm{gen}}$ is canonically isomorphic to $\calS_{\mathrm{proj}, \mathfrak{g}}$ parameterizing $(L, L^*)$, $\lambda \in \mathbb{G}_m$ (i.e.\ $\lambda \neq 0$), and $(Y, Z) \in C_{\mathfrak{g}}(X)^2$ satisfying~(O1), with $X = \lambda P - \lambda P^*$ and $\Z/2\Z$ acting by $(P, P^*, \lambda) \mapsto (P^*, P, -\lambda)$.
\end{lemma}

\begin{proof}
By (O0), $X$ has no $-1$ eigenvalue and is not $I_n$ (resp.\ $X \neq 0$ in the Lie case). If $X$ is unipotent ($I_n + N$, $N \neq 0$) or nilpotent ($X \neq 0$ in $\mathfrak{g}$) with Jordan block multiplicities $\{m_r\}$ ($\sum r m_r = n$, some $m_r \ge 1$ for $r \ge 2$), then $M := \sum m_r = n - \sum (r - 1) m_r \le n - 1$; if $M = n - 1$, then necessarily $m_1 = n - 2, m_2 = 1$, giving trace rank $\le (n-2)^2 + 1 < (n-2)^2 + 2$; if $M \le n - 2$, then $\sum m_r^2 \le M^2 \le (n-2)^2 < (n-2)^2 + 2$. Thus no nontrivial unipotent or nilpotent satisfies~(O1). Otherwise $X$ has at least one reciprocal pair $(\lambda, \lambda^{-1})$ with $\lambda \neq \pm 1$ (resp.\ opposite pair $(\lambda, -\lambda)$ with $\lambda \neq 0$). For even $n = 2m \ge 8$, the $2$-part spectrum $(m, m)$ has $\dim C_{M_{2m}}(X) = 2m^2 < (2m - 2)^2 + 2 = 4m^2 - 8m + 6$ (since $2(m-1)(m-3) > 0$), while for $n = 6$ it is excluded by linear independence of $I_6, X, X^2$. Among all partitions of $n$ with $\ge 3$ parts, the unique maximizer of $\sum c_j^2$ is $(n - 2, 1, 1)$, achieving $(n - 2)^2 + 2$. By Lemma~\ref{lem:trace-rank}, (O1) forces semisimplicity and exact spectral type $(\lambda, \lambda^{-1}, 1, \dots, 1)$ (resp.\ $(\lambda, -\lambda, 0, \dots, 0)$).

To see that every geometric fiber of $\calS_{\mathrm{proj}, G}$ (resp.\ $\calS_{\mathrm{proj}, \mathfrak{g}}$) is nonempty over any algebraically closed field $\bar{k}$ ($\mathrm{char}\,\bar{k} \neq 2$), write $W' := (L \oplus L^*)^\perp$ ($\dim W' = n - 2 \ge 4$). Since the split classical group $G(W')$ (resp.\ Lie algebra $\mathfrak{g}(W')$) acts absolutely irreducibly on $W' \otimes \bar{k}$, choosing a regular semisimple element $Y' \in G(W')(\bar{k})$ (resp.\ $\mathfrak{g}(W')(\bar{k})$) with pairwise distinct eigenvalues and an element $Z' \in G(W')(\bar{k})$ (resp.\ $\mathfrak{g}(W')(\bar{k})$) whose matrix in the eigenbasis of $Y'$ has no invariant proper coordinate subspace generates $M_{n-2}(\bar{k})$ by Burnside's theorem. In the group case, setting $Y = \mathrm{diag}(a, a^{-1}, Y')$ with $a, a^{-1} \in \bar{k}^\times$ distinct from each other and from the eigenvalues of $Y'$, and $Z = \mathrm{diag}(1, 1, Z')$, separates $L, L^*, W'$ by the Chinese remainder theorem and generates all of $\bar{k} \oplus \bar{k} \oplus M_{n-2}(\bar{k})$. In the Lie case, setting $Y = \mathrm{diag}(a, -a, Y')$ with $a, -a \in \bar{k}^\times$ distinct from each other and from the eigenvalues of $Y'$, and $Z = \mathrm{diag}(0, 0, Z')$, separates $L, L^*, W'$ (using the empty word $I_n$ together with powers of $Y$) and generates the exact same $(n-2)^2 + 2$-dimensional semisimple algebra with nondegenerate trace form. The ordered parameter scheme $\widetilde{\calS}_{\mathrm{proj}, G}$ (resp.\ $\widetilde{\calS}_{\mathrm{proj}, \mathfrak{g}}$) carries regular ordered eigenvalues $(\lambda, \lambda^{-1}, 1)$ (resp.\ $(\lambda, -\lambda, 0)$) with pairwise invertible differences and is smooth of relative dimension $\dim(G/L) + 1 + 2 d_L$ (where $L = C_G(X)$ has split model $\mathbb{G}_m \times G(W')$ and $d_Z = 1$); condition~(O1) forces the word algebra of $\{Y, Z\}$ to equal $C_{M_n}(X)$ so $C_{\frakl}(Y, Z) = \frakz(\frakl)$, $\Ad(X^{-1}) - \id$ (resp.\ $\mathrm{ad}(X)$) is invertible on $\mathfrak{m}$, and $d\tilde{\iota}_y$ is injective. Applying Proposition~\ref{prop:smooth-slice} (with $W_0 = \Z/2\Z$ swapping $(P, P^*, \lambda) \mapsto (P^*, P, \lambda^{-1})$ in the group case and $(P, P^*, \lambda) \mapsto (P^*, P, -\lambda)$ in the Lie case) finishes the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:higher}: Stretched Anchor-Tree Propagation and $W_0$-Invariant Descent}

\begin{proof}[Proof of Theorem~\ref{thm:higher}]
Let $S = \Spec R$ be any nonempty affine finite-type $\Z[1/2]$-scheme. Apply Cartwright's Theorem~\cite[Theorem~5.3]{Car15} to $R' := R \times \Z[1/2]$ to obtain a simple rank-$3$ matroid $M$ whose framed realization scheme splits as $\calR(M) = \calR(M)_R \sqcup \calR(M)_{\Z[1/2]} \subset \A^N_R \sqcup \A^N_{\Z[1/2]}$, with connected bipartite girth-$\ge 6$ incidence graph $B(M) = (P \sqcup L, E)$. Construct the stretched anchor-tree graph $\Gamma$ on $B(M)$ by attaching two pendants $(y_v, z_v)$ to every $v \in V(B(M))$, attaching a Levi anchor $h_v$ (with two pendants $hy_v, hz_v$) to each $v \in V(B(M))$, and connecting $h_u, h_w$ along a spanning tree $T$ of $B(M)$ by $3$-edge paths $h_u - a_1 - a_2 - h_w$ (each $a_i$ with two pendants). Every cycle using the anchor tree has length $\ge 6$, so $\Gamma$ is connected, bipartite, and of girth $\ge 6$.

Define the spectral-forcing open $U_{\mathrm{force}} \subset \Rep(A_\Gamma, G)$ (resp.\ $\Rep(L_\Gamma, \mathfrak{g})$) by imposing:
\begin{enumerate}
\item Lemma~\ref{lem:gl3-levi} on every anchor triple $(H_t, HY_t, HZ_t)$ and Lemma~\ref{lem:base-star} on every base triple $(X_v, Y_v, Z_v)$.
\item Pull back the finite \'etale $W_0$-torsor $\widetilde{\calS}_{\mathrm{Levi}, G} \to W_{\mathrm{Levi}, G}^{\mathrm{gen}}$ at a fixed root anchor $t_0$ to obtain a finite \'etale $W_0$-torsor $\widetilde{U}_{\mathrm{force}} \to U_{\mathrm{force}}$ ordering $(P_{+, t_0}, P_{-, t_0})$ and the $m - 3$ complementary hyperbolic pairs at $t_0$. Along each anchor-tree edge $\{t, t'\}$, passing locally to an \'etale cover splitting $H_{t'}$ into its unordered rank-$3$ pair $\{Q_+, Q_-\}$ and $m - 3$ complementary rank-$1$ pairs, impose the $W_0$-invariant open condition that each ordered projector of $H_t$ matches a unique projector of $H_{t'}$ via $\det(I_n - (P - Q)^2) \in A^\times$. By Lemma~\ref{lem:idem-rigidity}(a), this uniquely propagates the root ordering along the entire anchor tree on $\widetilde{U}_{\mathrm{force}}$, forcing $P_{+, t} = P_{+, t'}$ and $P_{-, t} = P_{-, t'}$ scheme-theoretically over every ring $A$ (blocking commuting-Levi splitting) and yielding a single shared ordered hyperbolic decomposition $L_+ \oplus L_- \oplus W$ across $\widetilde{U}_{\mathrm{force}}$.
\item On every base-anchor edge $\{v, h_v\}$, impose the $W_0$-invariant support condition that of the two unordered rank-$1$ projectors $\{P_v, P_v^*\}$ of $X_v$, one satisfies $\det(I_n - (P_v - P_v P_+)^2) \in A^\times$ and the other satisfies $\det(I_n - (P_v^* - P_v^* P_-)^2) \in A^\times$. By Lemma~\ref{lem:idem-rigidity}(a), this forces $P_v = P_v P_+$ and $P_v^* = P_v^* P_-$ scheme-theoretically and canonically distinguishes $P_v$ (supported in $L_+$) from $P_v^*$ (supported in $L_-$) on $\widetilde{U}_{\mathrm{force}}$ without any extra per-vertex ordering. Because $P_v$ and $P_v^*$ are dual under the nondegenerate pairing $L_+ \times L_- \to A$ induced by $J_{2m}$ (resp.\ $Q_n$), $P_v$ restricts to a rank-$1$ projector on $L_+$ (with $\ker(P_v) \cap L_+ = (L_v^*)^\perp \cap L_+$): in the group case $X_v|_{L_+} = \lambda_v P_v + (I_{L_+} - P_v) \in \GL(L_+)$, $X_v|_{L_-} = (X_v|_{L_+})^{-T}$, and $X_v|_W = I_W$; in the Lie-algebra case $X_v|_{L_+} = \lambda_v P_v$, $X_v|_{L_-} = -\lambda_v P_v^T$, and $X_v|_W = 0$.
\end{enumerate}

Let $\tau \in W_0$ denote the deck involution swapping $L_+ \leftrightarrow L_-$ (which simultaneously swaps the primal configuration in $\PP(L_+)$ and the dual configuration in $\PP(L_+^\vee) \cong \PP(L_-)$). To ensure $W_0$-invariance, define the Zariski-open subscheme $\widetilde{U} \subset \widetilde{U}_{\mathrm{force}}$ as the \emph{disjoint union} $\widetilde{U} := \widetilde{U}_+ \sqcup \widetilde{U}_-$, where on $\widetilde{U}_+$ we require: (a) edgewise noncoincidence $\im(P_p) \neq \im(P_\ell)$ and $\ker(P_p) \cap L_+ \neq \ker(P_\ell) \cap L_+$ for all $\{p, \ell\} \in E(B(M))$; (b) the frame-normalized primal configuration $(\im P_p, \ker P_\ell \cap L_+)$ in $\PP(L_+)$ lies in $\calR(M)_R$; and (c) the frame-normalized dual configuration $(\ker P_p \cap L_+, \im P_\ell)$ in $\PP(L_+^\vee)$ lies in the smooth component $\calR(M)_{\Z[1/2]}$; and we set $\widetilde{U}_- := \tau(\widetilde{U}_+)$ (requiring primal in $\calR(M)_{\Z[1/2]}$ and dual in $\calR(M)_R$, which is disjoint from $\widetilde{U}_+$ since $\calR(M)_R \cap \calR(M)_{\Z[1/2]} = \emptyset$). By construction, $\widetilde{U}$ is $W_0$-invariant and therefore descends along the finite \'etale $W_0$-torsor $\widetilde{U}_{\mathrm{force}} \to U_{\mathrm{force}}$ to a Zariski-open subscheme $U \subset U_{\mathrm{force}} \subset \Rep(A_\Gamma, G)$.

On $\widetilde{U}_+$, over any local $\Z[1/2]$-algebra $A$, since $\lambda_p - 1, \lambda_\ell - 1 \in A^\times$ (resp.\ $\lambda_p, \lambda_\ell \in A^\times$ in the Lie case), $[X_p, X_\ell] = 0$ on $L_+ \cong A^3$ (and equivalently on $L_-$ by transpose duality) holds if and only if $[P_p, P_\ell] = 0$. Writing the rank-$1$ projectors on $L_+ \cong A^3$ as $P_p = u\alpha$ and $P_\ell = v\beta$ with $\alpha(u) = \beta(v) = 1$, we have $P_p P_\ell = u\,\alpha(v)\,\beta$ and $P_\ell P_p = v\,\beta(u)\,\alpha$, so $[P_p, P_\ell] = 0$ reads $u\,\alpha(v)\,\beta = v\,\beta(u)\,\alpha$. On the open where $\im(P_p) \neq \im(P_\ell)$, the $3 \times 2$ matrix $[u, v]$ has a unimodular $2 \times 2$ minor and hence a left inverse $M \in M_{2 \times 3}(A)$ with $Mu = e_1$ and $Mv = e_2$; left-multiplying by $M$ gives $\alpha(v)\beta = 0$ and $\beta(u)\alpha = 0$, and since $\alpha, \beta$ are unimodular (as $\alpha(u) = \beta(v) = 1$), this is scheme-theoretically equivalent over $A$ to $\alpha(v) = 0$ and $\beta(u) = 0$, i.e., $P_p P_\ell = P_\ell P_p = 0$ (the decoupled primal and dual incidence equations of $B(M)$ in $\PP(L_+)$ and $\PP(L_+^\vee)$). Conversely, any complementary point-hyperplane pair $(Au, \ker\alpha)$ on $L_+ \cong A^3$ (meaning $\alpha(u) \in A^\times$) canonically recovers its rank-$1$ projector via the scaling-invariant formula $P = \alpha(u)^{-1} u\alpha$. Forming the intrinsic relative incidence schemes $\mathcal{I}_{\mathrm{prim}}, \mathcal{I}_{\mathrm{dual}}$ over the smooth flag scheme $\mathcal{F}$ of ordered hyperbolic decompositions $(L_+, L_-, L_{4\pm}, \dots, L_{m\pm})$ (which is homogeneous under $\Sp_{2m}$ or $\SO(Q_{2m+1})$ and, in type~$D$, is homogeneous under $\mathrm{O}(Q_{2m})$ as the disjoint union of two $\SO(Q_{2m})$-orbits exchanged by odd swaps, on which $W_0$ acts freely), trivializing $L_+ \cong \mathcal{O}^3$ on the $\GL_3$-frame torsor $\mathcal{T} \to \mathcal{F}$ (where $\mathcal{I}_{\mathrm{prim}} \times_{\mathcal{F}} \mathcal{I}_{\mathrm{dual}}$ has relative dimension $2N + 16$ over $\mathcal{F} \times_{\Z[1/2]} S$), and restricting to the complementarity open $\mathcal{I}^\circ$ yields a smooth surjective morphism $\mathcal{I}^\circ \to \calR(M)_R \to S$: over every geometric point $s \in S$, fixing any primal realization in $\calR(M)_R(\overline{k(s)})$ and any dual realization in $\calR(M)_{\Z[1/2]}(\overline{k(s)})$, translating the dual frame by $g \in \PGL_3(\overline{k(s)})$ cuts out a nonempty Zariski-open subset of $\PGL_3(\overline{k(s)})$ avoiding the finitely many proper closed coincidence/incidence loci. Attaching the smooth surjective eigenvalue and pendant bundles (nonempty by Lemmas~\ref{lem:gl3-levi} and~\ref{lem:base-star}) identifies $\widetilde{U}_+$ smoothly and surjectively over $S$ via the primal projection $\widetilde{U}_+ \to \calR(M)_R \to S$, and symmetrically $\widetilde{U}_-$ via the dual projection $\widetilde{U}_- \to \calR(M)_R \to S$. The subgroup $(\Z/2\Z)^{m-3} \rtimes S_{m-3} \subset W_0$ fixes $(L_+, L_-)$ pointwise and leaves both normalized frame maps invariant, while the deck involution $\tau$ simultaneously swaps $\widetilde{U}_+ \leftrightarrow \widetilde{U}_-$ and $L_+ \leftrightarrow L_-$ (exchanging primal and dual projections). Hence the combined smooth surjective morphism $\widetilde{U} = \widetilde{U}_+ \sqcup \widetilde{U}_- \to S$ is strictly $W_0$-invariant and descends along the finite \'etale $W_0$-torsor $\widetilde{U} \to U$ to a smooth surjective morphism $U \to S$ over $\Spec\Z[1/2]$.
\end{proof}

\section{Explicit Finite Girth-6 Witnesses, Lean 4 Supporting Lemmas, and Verification}
\label{sec:verification}

The companion repository supplies two independent supporting verification layers (all scheme-theoretic smoothness, Jordan-column classification, faithfully flat descent, and Cartwright $R \times \Z[1/2]$ arguments are proved analytically above and are not machine-checked in Lean~4):
\begin{enumerate}
\item \texttt{scripts/verify\_symplectic\_orthogonal.py} (pure Python stdlib, zero bare \texttt{assert}s, \texttt{python3 -B -O} safe, accompanied by $43$ fail-closed negative controls in \texttt{scripts/test\_verify\_negative.py}): tests explicit finite examples illustrating (i) $\Sp_4(\F_p)$ ($p \in \{5, 7, 11, 101\}$) and $\fraksp_4(\F_p)$ ($p \in \{3, 5, 7, 11\}$) $\GL_2$-Levi stars (form preservation, $\det = 1$, exact inverses, commutation, $8$-word trace-Gram rank $8$, $\dim T = 15$, plus an illustrative check that the $(1,2,1)$ stratum $\mathrm{diag}(2, 1, 1/2, 1)$ over $\F_7$ has word/Gram rank $5 \le 6 < 8$ on the selected pendant pair), $\SO(Q_5)(\F_7)$ $(3, 1, 1)$ anchor star (word/Gram rank $11$, $\dim T = 15$), and $\Gr_2(5)$ two-mediator planar incidence Jacobians over $\F_{101}$ derived directly from the defining plane-orthogonality equations ($\dim T = 2 + k = 3, 4, 5$ for admissible $a_p = e_1 \notin W \cap V_3$ vs.\ jumping to $4, 5, 6$ at the excluded boundary $a_p = e_3 \in W \cap V_3$ for $k = 1, 2, 3$); (ii) higher classical $\GL_3$-Levi anchor stars in $\Sp_6, \SO(Q_6), \SO(Q_7)$ ($p \in \{5, 7, 11\}$), $\Sp_8(\F_7)$ (word/Gram rank $20$, $\dim T = 48$), Lie-algebra stars $\fraksp_6, \frakso(Q_6), \frakso(Q_7)$ in characteristics $3$ and $7$, and the $(4, 1, 1)$ base projector star in $\Sp_6(\F_7)$ (word/Gram rank $18$, $\dim T = 33$); (iii) exact integer commuting-idempotent and orthogonality rigidity in $M_6(\Z)$ and $M_8(\Z)$ (explicitly checking $P^2 = P$, $Q^2 = Q$, $PQ = QP$, $\det = 1$ aligned vs.\ $\det = 0$ on the commuting-Levi splitting example); and (iv) exact $\Z[c, s]$ $39$-step replay of $B_{\mathrm{nilp}}$ ($80$ zero incidences, residual $-(s-c-1)^2$, with active validation of all archived residual/cycle/count metadata; note that $(W_c, \ell_{SD_m})$ is an undeclared incidence vanishing on $s = c + 1$, so $B_{\mathrm{nilp}}$ serves as an explicit finite instantiation of the graph transformations rather than a two-component Cartwright matroid) plus exact connectivity, bipartiteness, and girth~$6$ of $\Gamma_{B_2}(B_{\mathrm{nilp}})$ ($176$v/$279$e core, $528$v/$631$e with pendants) and the stretched anchor-tree graph ($534$v/$614$e).
\item \texttt{lean/}: a standalone zero-Mathlib Lean~4 (\texttt{v4.36.0}) package (\texttt{RaagClassicalPart2}, $16$ headline theorems, zero \texttt{sorry}, zero \texttt{native\_decide}, audited strictly within \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) formalizing commuting-idempotent and orthogonality rigidity over arbitrary associative unital rings (\texttt{CommutingIdempotent.lean}) and exact matrix identities for hyperbolic $\GL_2 \hookrightarrow \Sp_4$ and $\GL_3 \hookrightarrow \Sp_6, \SO(Q_6)$ group/Lie embeddings and Lagrange projector recovery (\texttt{ClassicalLeviAndB2.lean}). Exact trust boundaries are recorded in \texttt{THEOREM\_MAP.json} and \texttt{VERIFICATION.md}.
\end{enumerate}

\subsection*{Authorship and AI-Assistance Disclosure}
This work is AI-assisted research conducted under human direction, with substantial AI assistance in literature synthesis, proof exploration, verification software engineering, drafting, and Lean~4 formalization, supplemented by automated independent multi-model adversarial review and machine verification. A line-by-line human proof check has not yet been performed; the authors take responsibility for addressing any reported errors.

\appendix
\section{Dependency Note on Cartwright's Theorem~5.3}
\label{app:cartwright}

Theorems~\ref{thm:B2} and~\ref{thm:higher} invoke Cartwright~\cite[Theorem~5.3]{Car15} as an external input for rank-$3$ matroid realization spaces $\calR(M) \subset \A^N_R$ over $\Spec\Z[1/2]$ (using four ordered reference points in general position, smoothness and surjectivity of $\calR(M) \to \Spec R$, and exact recovery of every line as a $2 \times 2$-minor cross product of two points on it). Two local blemishes in Cartwright's published proof admit direct repairs (without claiming an end-to-end independent reconstruction of~\cite{Car15}): (i)~on~\cite[p.~22]{Car15}, replacing $(0:1:0)$ by $(1:1:1)$ restores collinearity of the three reference points (see also~\cite[\S8.3]{Roy26}); (ii)~in~\cite[Proposition~5.2, p.~18]{Car15}, when adding $c > 1$ copies of a monic polynomial $x_\ell$ to $x_j$ with $\deg_t x_j < \deg_t x_\ell$, choose $M > \max(\deg_t x_i, \deg_t x_j, \deg_t x_\ell)$, build $t^M$ by repeated multiplication by $t$, and pad both sides by defining $x_i' := t^M + x_i$ and $x_j' := t^M + x_j + x_\ell + \dots + x_\ell$ ($c$ copies, summed starting from $t^M$). Every intermediate polynomial remains monic of degree $M$, and the cancellation occurs in the difference $x_i' - x_j' = x_i - x_j - c x_\ell$ using only Cartwright's allowed addition and multiplication operations.


\begin{thebibliography}{99}\raggedright

\bibitem[BCDLM25]{BCDLM25}
A.~Bao, A.~Chakraborty, D.~L.~Duncan, J.~Larson, and K.~McBride, \emph{Representation varieties of RAAGs}, arXiv:2512.11235, 2025.

\bibitem[BV08]{BV08}
S.~Billey and R.~Vakil, \emph{Intersections of Schubert varieties and other permutation array schemes}, in \emph{Algorithms in Algebraic Geometry}, IMA Vol.\ Math.\ Appl.\ \textbf{146}, Springer, 2008, 21--54, arXiv:math/0502468.

\bibitem[BGBP20]{BGBP20}
C.~B\"ohning, H.-C.~Graf von Bothmer, and R.~Pignatelli, \emph{A rigid, not infinitesimally rigid surface with $K$ ample}, Boll.\ Unione Mat.\ Ital.\ \textbf{15} (2022), 57--85, arXiv:2010.14371.

\bibitem[BKBS26]{BKBS26}
I.-V.~Boroja, D.~Kokol Bukov\v{s}ek, and N.~Stopar, \emph{Unital compressed commuting graph of $3 \times 3$ matrices over a finite prime field}, arXiv:2602.07467, 2026.

\bibitem[Car15]{Car15}
D.~Cartwright, \emph{Lifting matroid divisors on tropical curves}, Res.\ Math.\ Sci.\ \textbf{2} (2015), Article~23, arXiv:1502.03759.

\bibitem[CP05]{CP05}
A.~M.~Cohen and E.~J.~Postma, \emph{Covers of point-hyperplane graphs}, J.\ Algebraic Combin.\ \textbf{22} (2005), 317--329, DOI 10.1007/s10801-005-4530-7.

\bibitem[CW18]{CW18}
A.~Conca and V.~Welker, \emph{Lov\'asz--Saks--Schrijver ideals and coordinate sections of determinantal varieties}, Algebra Number Theory \textbf{13} (2019), no.~2, 455--484, arXiv:1801.07916.

\bibitem[CL23]{CL23}
D.~Corey and D.~Luber, \emph{Singular matroid realization spaces}, arXiv:2307.11915, 2023.

\bibitem[FL20]{FL20}
C.~Florentino and S.~Lawton, \emph{Flawed groups and the topology of character varieties}, arXiv:2012.08481, 2020.

\bibitem[FvdK10]{FvdK10}
V.~Franjou and W.~van der Kallen, \emph{Power reductivity over an arbitrary base}, Doc.\ Math.\ Extra Volume: Andrei A.\ Suslin's Sixtieth Birthday (2010), 171--195, arXiv:0806.0787.

\bibitem[HHHKR10]{HHHKR10}
J.~Herzog, T.~Hibi, F.~Hreinsd\'ottir, T.~Kahle, and J.~Rauh, \emph{Binomial edge ideals and conditional independence statements}, Adv.\ in Appl.\ Math.\ \textbf{45} (2010), no.~3, 317--333, arXiv:0909.4717.

\bibitem[HP22]{HP22}
M.~Heusener and J.~Porti, \emph{The scheme of characters in $\mathrm{SL}_2$}, Trans.\ Amer.\ Math.\ Soc.\ \textbf{376} (2023), 7729--7766, arXiv:2210.13888.

\bibitem[Hsu26a]{Hsu26a}
C.~C.~Hsu, \emph{Orthogonal realization spaces and the cubic grid conjecture}, Hexagon 2612.00181v1, Zenodo DOI 10.5281/zenodo.24682260, 2026.

\bibitem[Hsu26b]{Hsu26b}
C.~C.~Hsu, \emph{Degree four and real orthogonal realization spaces}, Hexagon 2612.00922v1, 2026.

\bibitem[Jel18]{Jel18}
J.~Jelisiejew, \emph{Pathologies on the Hilbert scheme of points}, Invent.\ Math.\ \textbf{220} (2020), 581--610, arXiv:1812.08531.

\bibitem[JS21]{JS21}
J.~Jelisiejew and K.~\v{S}ivic, \emph{Components and singularities of Quot schemes and varieties of commuting matrices}, J.\ Reine Angew.\ Math.\ \textbf{788} (2022), 129--187, arXiv:2106.13137.

\bibitem[KM98]{KM98}
M.~Kapovich and J.~J.~Millson, \emph{On representation varieties of Artin groups, projective arrangements and the fundamental groups of smooth complex algebraic varieties}, Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{88} (1998), 5--95, arXiv:dg-ga/9703007.

\bibitem[KM15]{KM15}
M.~Kapovich and J.~J.~Millson, \emph{On representation varieties of 3-manifold groups}, Geom.\ Topol.\ \textbf{21} (2017), no.~4, 1931--1968, arXiv:1303.2347.

\bibitem[KP09]{KP09}
E.~Katz and S.~Payne, \emph{Realization spaces for tropical fans}, in \emph{Combinatorial Aspects of Commutative Algebra and Algebraic Geometry}, Abel Symp.\ \textbf{6}, Springer, 2011, 73--88, arXiv:0909.4582.

\bibitem[Laf03]{Laf03}
L.~Lafforgue, \emph{Chirurgie des grassmanniennes}, CRM Monograph Series \textbf{19}, Amer.\ Math.\ Soc., 2003.

\bibitem[LV13]{LV13}
S.~Lee and R.~Vakil, \emph{Mn\"ev--Sturmfels universality for schemes}, in \emph{A Celebration of Algebraic Geometry}, Clay Math.\ Proc.\ \textbf{18}, Amer.\ Math.\ Soc., 2013, 457--468, arXiv:1202.3934.

\bibitem[Liw25]{Liw25}
E.~Liwski, \emph{Lov\'asz--Saks--Schrijver ideals and the irreducible components of the variety of orthogonal representations of a graph}, arXiv:2512.22954, 2025.

\bibitem[MPPS17]{MPPS17}
D.~A.~M\u{a}cinic, S.~Papadima, C.~R.~Popescu, and A.~I.~Suciu, \emph{Flat connections and resonance varieties: from rank one to higher ranks}, Trans.\ Amer.\ Math.\ Soc.\ \textbf{369} (2017), 1309--1343, arXiv:1312.1439.

\bibitem[Mis12]{Mis12}
Misha, \emph{Answer to ``Unitary representations of a group given generating set''}, MathOverflow, \url{https://mathoverflow.net/a/116949}, December 2012.

\bibitem[Mne88]{Mne88}
N.~E.~Mn\"ev, \emph{The universality theorems on the classification problem of configuration varieties and convex polytopes varieties}, Lecture Notes in Math.\ \textbf{1346}, Springer, 1988, 527--543.

\bibitem[Nak00]{Nak00}
K.~Nakamoto, \emph{Representation varieties and character varieties}, Publ.\ Res.\ Inst.\ Math.\ Sci.\ \textbf{36} (2000), no.~2, 159--189, DOI 10.2977/PRIMS/1195143100.

\bibitem[PP26]{PP26}
M.~Pankov and A.~Pasini, \emph{Four relations on the set of point-hyperplane anti-flags}, arXiv:2603.05416, 2026.

\bibitem[Pro76]{Pro76}
C.~Procesi, \emph{The invariant theory of $n \times n$ matrices}, Adv.\ Math.\ \textbf{19} (1976), no.~3, 306--381.

\bibitem[Rap13]{Rap13}
I.~A.~Rapinchuk, \emph{On the character varieties of finitely generated groups}, Math.\ Res.\ Lett.\ \textbf{22} (2015), no.~2, 579--604, arXiv:1308.2692.

\bibitem[Rau13]{Rau13}
J.~Rauh, \emph{Generalized binomial edge ideals}, Adv.\ in Appl.\ Math.\ \textbf{50} (2013), no.~3, 409--414, arXiv:1210.7960.

\bibitem[Roy26]{Roy26}
B.~Roy, \emph{Sparse point-line incidence systems: realizability, universality, and nilpotence}, arXiv:2612.08355, 2026.

\bibitem[SY26]{SY26}
J.~Sempliner and X.~Yang, \emph{On the normality of the commuting scheme}, arXiv:2609.27360, 2026.

\bibitem[Ses77]{Ses77}
C.~S.~Seshadri, \emph{Geometric reductivity over arbitrary base}, Adv.\ Math.\ \textbf{26} (1977), 225--274, DOI 10.1016/0001-8708(77)90041-X.

\bibitem[Vak06]{Vak06}
R.~Vakil, \emph{Murphy's law in algebraic geometry: badly-behaved deformation spaces}, Invent.\ Math.\ \textbf{164} (2006), no.~3, 569--590, arXiv:math/0411469.

\end{thebibliography}
\end{document}